\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathrm d}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}

\newcommand{\cA}{\mathcal A}
\newcommand{\cS}{\mathcal S}
\newcommand{\cL}{\mathcal L}

\newcommand{\cF}{\mathcal F}
\newcommand{\cK}{\mathcal K}

\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\eps}{\varepsilon}

\newcommand{\pd}{\partial}
\newcommand{\ang}{\langle}
\newcommand{\rang}{\rangle}

\newcommand{\gk}{g_K}
\newcommand{\ph}{\varphi}
\newcommand{\oh}{\Omega_H}
\newcommand{\wgt}{\varpi}
\title[Nonlinear instability of rotating Kerr]{Nonlinear instability of rotating subextremal Kerr with massive scalar or Proca fields and of its vacuum torus products}
\author{Ian D'Ambrosio}
\date{December 28, 2026}
\hypersetup{pdfauthor={Ian D'Ambrosio},
  pdftitle={Nonlinear instability of rotating subextremal Kerr with massive scalar or Proca fields and of its vacuum torus products}}
\makeatletter
\let\originalauthors\@setauthors
\renewcommand{\@setauthors}{\originalauthors
  \nobreak\smallskip
  {\centering\small Nth Research Collective\par}}
\makeatother
\begin{document}
\begin{abstract}
We prove nonlinear Lyapunov instability of every rotating subextremal Kerr black hole coupled to a real scalar or Proca field of any positive mass.
We also prove vacuum instability of its product with any positive-dimensional flat torus, including a circle of arbitrary length.
Smooth complete constraint data approach the reference data, yet a curvature invariant departs by a fixed amount in a prescribed exterior annulus.
We construct growing modes at fixed mass and fixed superradiant azimuthal number. Their growth rates have logarithm asymptotic to $-4\ell\log\ell$ as the angular index $\ell$ tends to infinity.
We realize a mode as the leading term of an exact solution in the distant past. This avoids any assumption that the mode grows fastest.
\end{abstract}
\maketitle
\section{The instability statement}

Fix the black hole first, then prescribe the field mass. Can arbitrarily small perturbations of the coupled equations produce a curvature change that no change of Kerr parameters can explain?
The answer is yes for every $0<|a|<M$ and every $\mu>0$.
For a vacuum product the compact directions supply the mass. A short circle forces even its lowest nonzero frequency to be large. This is why a result for selected masses alone does not suffice.

\subsection*{Background and scope}
Damour, Deruelle and Ruffini identified the massive scalar field as a candidate for instability \cite[\S1.5]{SR}. Zouros and Eardley \cite{ZE} estimated the growth rate for large $M\mu$. Detweiler \cite{Det} did so for small $M\mu$.
Dolan \cite{Dolan} computed scalar growth rates numerically.
Eperon, Ganchev and Santos \cite{EGS} predicted scalar instability for every positive mass. For $m=\ell\to\infty$ they predicted the leading term $-4\ell\log\ell$ in the logarithm of the growth rate. At fixed $m$ and fixed overtone, Stirling's formula applied to Detweiler's small-mass expression \cite[(14)--(15)]{SMrate} already gives this term formally. That approximation gives no uniform error bound as $\ell\to\infty$. We prove the rate at fixed $m$ for every $0<\mu<m\Omega_H$.
Shlapentokh-Rothman \cite{SR} proved mode instability for open sets of masses on every rotating subextremal Kerr background and raised the nonlinear question.
For fixed $m>0$ and positive rotation, Y.~Shmalo \cite{Shmalo} claims a count of growing scalar modes for $\mu>m\Omega_H$. We use the opposite inequality. Physics Commons issue 8180 \cite{PC8180} describes trapping and a WKB barrier exponent $-4m\log m$ at large $m$. A barrier estimate alone does not determine the sign of growth. We prescribe the mass and prove nonlinear departure.

The construction of stationary black holes with scalar hair by Chodosh and Shlapentokh-Rothman \cite{CSR} concerns a different question from dynamical departure.
Dolan \cite{DolanV} computed growing Proca modes. East and Pretorius \cite{EP} studied nonlinear evolution for a complex vector field numerically.
Cardoso and Yoshida \cite{CY} related compact directions to massive modes. Ishibashi, Pani, Gualtieri and Cardoso \cite{IPGC} predicted linear instability even for very small compact directions.
Dias, Lingetti, Pani and Santos \cite{DLPS} found growing massive spin-two modes numerically and related them to Kerr strings. For separation see Dias and Santos \cite{DS}.

The Gregory--Laflamme instability operates even without rotation.
For the Schwarzschild black string, Collingbourne \cite[Theorem~1.1]{Coll} proved linear vacuum instability for a band of longitudinal wave numbers.
His result includes circles of radius $R>4M$.
Our argument requires rotation but places no lower bound on $R$.
It uses superradiance and gives departure for solutions of the nonlinear vacuum equations.
We use the spin-two ansatz and spectral curve of Gray, Skoup\'y and Witzany \cite{GSW}. Section~\ref{sec:string} verifies the identities we need.

The departure occurs in finite time. We do not determine the final state or give a departure size uniform in the parameters.
We exclude zero rotation and extremality. The vacuum result requires an extra dimension and says nothing about instability of four-dimensional vacuum Kerr.
We study a sequence of growing modes, not the largest growth rate asked for in \cite[Milestone~1]{Ma}.

\subsection*{How the proof works}
The first difficulty is the sign of a number smaller than every inverse power of the angular index.
We match the horizon solution to a bound state far from the hole. Instead of approximating the imaginary part by subtraction of approximate frequencies, we keep the exact horizon flux at real frequency.
It fixes the sign. The size of the radial solution across the intervening barrier determines the logarithmic rate.

The second difficulty is time. An energy estimate can amplify a nonlinear error much faster than the selected mode grows.
We start in the past and solve to every order before applying that estimate.
Sections~\ref{sec:inverse}--\ref{sec:energy} construct the expansion and remove its error. The nonlinear argument rests on the massless inverse theorems of Andersson, H\"afner and Whiting \cite{AHW}.
Resonances introduce powers of time. In the scalar recursion we recover the gauge after constructing the coefficients. Only for nonzero torus harmonics do we recover the gauge before taking residues.

Section~\ref{sec:glue} completes the initial slice by changing the data behind the horizon.
Section~\ref{sec:vacuum} treats tori of dimension at least two. The missing polarization on a circle requires a tensor on Kerr rather than a scalar.
Section~\ref{sec:proca} treats the vector field.

\subsection*{Setting and statements}

Use signature $(-,+,+,+)$ and absorb $8\pi$ in the field and potential. We study
\begin{equation}\label{eq:system}
 \begin{gathered}
 \Ric(g)=\dd\phi\otimes\dd\phi+V(\phi)g,\qquad
 \Box_g\phi=V'(\phi),\\
 V(0)=V'(0)=0,\quad V''(0)=\mu^2>0 .
 \end{gathered}
\end{equation}
Here $\phi$ is real and $V$ is smooth near zero. In particular $V(z)=\mu^2 z^2/2$ gives the ordinary massive Einstein--Klein--Gordon equations. The field stays in a region where $V\ge0$.

Let $\gk=g_{M,a}$, $M>0$, $0<|a|<M$, and put
\[
 b=\sqrt{M^2-a^2},\qquad r_\pm=M\pm b,\qquad
 \Delta=(r-r_+)(r-r_-),\qquad \oh=\frac{a}{2Mr_+}.
\]
We describe the exterior evolution precisely. Fix $r_-<r_0<r_+$ and use $X=[r_0,\infty)\times S^2$ with a stationary time $\tau$ smooth across the future horizon, with uniformly spacelike slices, equal to Boyer--Lindquist time $t$ for large $r$ up to a constant. Such a choice is described in Section~\ref{sec:inverse}. At $r_0$ all future causal vectors point to decreasing $r$. No boundary condition is imposed. We call $\{r>r_+\}$ the background exterior. Spatial norms use any smooth positive reference metric and stationary frames, Euclidean at infinity, with the usual finite atlas on compact sets. For spacetime fields write
\[
 \|u\|_{k,\eta}(\tau)=
 \sum_{j=0}^k\|e^{\eta r}\pd_\tau^j u(\tau)\|_{H^{k-j}(X)}.
\]
The tensor frames used to compare metrics are regular across the horizon.

\begin{theorem}[Nonlinear instability]\label{thm:main}
For every choice above and every open annulus $r_+<R_1<r<R_2<\infty$, there exist a smooth solution of \eqref{eq:system} on $(-\infty,0]\times X$, a number $\gamma>0$, and $0<\eta<\gamma$ such that for every integer $k\ge 0$,
\begin{align}
 \|\phi-\phi_{\rm lin}\|_{k,\eta}+\|g-\gk\|_{k,\eta}
      &=O_k(e^{3\gamma\tau/2})\quad(\tau\longrightarrow-\infty),\label{eq:asym}\\
 \phi_{\rm lin}&=\Rea\left(e^{(\gamma-i\omega_R)\tau}u\right)
 \quad\text{with }0<\omega_R<\mu .\nonumber
\end{align}
Here $u$ is smooth, exponentially decreasing, has a single nonzero azimuthal number, and gives a nonzero linearized scalar mode. The time slices stay uniformly spacelike and the inner boundary stays strictly outgoing from $X$. At some $p$ in the specified annulus at time zero,
\begin{equation}\label{eq:observable}
 |\phi(p)|\ge c>0,\qquad
 \Ric_{\alpha\beta}(g)\Ric^{\alpha\beta}(g)(p)\ge c'>0.
\end{equation}
One can take infinitely many different leading frequencies.

In particular there are smooth, exact constraint data tending to the Kerr data on $X$ in every finite differentiability order, exponentially localized at spatial infinity, whose developments exhibit \eqref{eq:observable} with the same constants. Their ADM mass and angular momentum are unchanged. For a sequence obtained by starting at time $-T$, the waiting time is $\gamma^{-1}\log(1/\eps)+O(1)$, where $\eps$ is the size of the initial perturbation in any fixed sufficiently high one of the norms above on Cauchy data.

These examples can also be realized by smooth complete asymptotically flat data tending to data on a fixed two-ended Kerr slice. In this assertion one retains the evolution on $r\ge r_1$ for any fixed $r_0<r_1<r_+$. At the other end the data are exactly Kerr with parameters tending to the original ones.
\end{theorem}

The norm on Cauchy data means the spatial metric and field in weighted $H^k$ and their second fundamental form and normal derivative in weighted $H^{k-1}$, respectively, taking differences from the background. On the second end convergence is in the ordinary asymptotically flat sense, with the change of Kerr parameters allowed. The theorem is a Lyapunov instability statement. The curvature test vanishes for \emph{every} Kerr metric under \emph{every} coordinate change. We prove finite-time departure in a regular exterior evolution. We make no assertion about a global event horizon for the perturbed metric after this evolution, the eventual spin, or a uniform lower bound on the size of the departure as the parameters vary. The vacuum stability problem and the extremal and nonrotating cases are separate.

\begin{theorem}[Fixed mass and fixed azimuth]\label{thm:linear}
Choose \emph{any} $m\in\Z$ with $m\oh>\mu$. For every sufficiently large integer $\ell$ there is a separated growing solution of $(\Box_{\gk}-\mu^2)\psi=0$, smooth at the future horizon and exponentially decreasing at infinity on the above slices. In the convention $e^{-i\omega t+im\ph}$ its frequency satisfies, with $L=\ell+1/2$ and $\alpha=M\mu^2$,
\begin{equation}\label{eq:freq}
 \omega^2-\mu^2=-\alpha^2 L^{-2}+\alpha^2 L^{-3}+o(L^{-3}),
 \; \Ima\omega>0,\quad
 \lim_{\ell\to\infty}\frac{\log(M\Ima\omega)}{\ell\log\ell}=-4 .
\end{equation}
Here $\Rea\omega>0$ and $\ell$ labels the angular eigenvalue continued from $\ell(\ell+1)$.
\end{theorem}

Baybay and Grosvenor \cite{BGpoly} impose polynomial termination. The exterior conditions require only that the ingoing and decaying radial solutions be proportional. Thus the branch in Theorem~\ref{thm:linear} need not satisfy that extra restriction.

\section{The horizon solution at a fixed radius}

We use Boyer--Lindquist coordinates and $\Sigma=r^2+a^2\cos^2\theta$. In these coordinates
\[
 \gk=-\frac{\Delta}{\Sigma}(\dd t-a\sin^2\theta\,\dd\ph)^2
 +\frac{\sin^2\theta}{\Sigma}\big((r^2+a^2)\dd\ph-a\,\dd t\big)^2
 +\frac{\Sigma}{\Delta}\dd r^2+\Sigma\dd\theta^2 .
\]
Let $\lambda=\omega^2-\mu^2$ and take the branch $\omega(0)=\mu$. Throughout Sections 2--4 all constants may depend on $M,a,\mu,m$ and the fixed matching radius $R$. Substituting $e^{-i\omega t+im\ph}S(\theta)F(r)$ in the scalar equation using $\sqrt{|\det\gk|}=\Sigma\sin\theta$ gives
\begin{align}
 \left(-\frac1{\sin\theta}\pd_\theta\sin\theta\,\pd_\theta
        +\frac{m^2}{\sin^2\theta}-a^2\lambda\cos^2\theta\right)S
       &=A_\ell(\lambda)S,\label{eq:ang}\\
 (\Delta F')'+\left(\frac{K^2}{\Delta}-\mu^2r^2
              -a^2\omega^2+2am\omega-A_\ell\right)F&=0,\label{eq:rad}\\
 K&=(r^2+a^2)\omega-am .\notag
\end{align}
In the fixed $m$ subspace of $L^2(S^2)$ the unperturbed eigenvalues are simple.
On each circle of radius $1/2$ around such an eigenvalue, the free resolvent has norm at most two.
Its product with the perturbation has norm at most $2a^2|\lambda|$.
Thus the contour projection is holomorphic on a disk independent of $\ell$ and keeps rank one.
On a smaller disk its distance from the original projection is less than one by the resolvent series.
Projecting the original eigenvector gives a nonvanishing holomorphic choice.
Spectral inclusion for a bounded perturbation of a self-adjoint operator and Cauchy's estimate on a still smaller disk give
\[
 A_\ell=\ell(\ell+1)+O(|\lambda|),\qquad
 \pd_\lambda A_\ell=O(1).
\]
The eigenvalue is real on the real axis. Elliptic regularity gives a smooth angular factor including $e^{im\ph}$.

Choose $R>r_+$ large but fixed. Put $y=\sqrt{\Delta}F$ outside the horizon. Define
\[
 \nu=-iK(r_+)/b,\qquad x=\operatorname{arcosh}((r-M)/b),
 \qquad w=(\sinh x)^{1/2} F.
\]
The horizon solution is fixed by $w/x^{1/2+\nu}\to1$ as $x\downarrow0$, with the Frobenius series in even powers of $x$. At $\lambda=0$, $\nu$ is nonzero purely imaginary. Shrink the disk so $|\Rea\nu|<1/4$ and the exponents remain distinct and nonresonant. In ingoing coordinates $v=t+r_*$, $\ph_*=\ph+\int a/\Delta\,\dd r$, where $r_*'=(r^2+a^2)/\Delta$, the radial factor is $e^{i\int K/\Delta\,\dd r} F$. This cancels the power $(r-r_+)^{\nu/2}$ exactly. Thus this branch continues smoothly through the future horizon, and the regular radial equation continues the solution down to $r_0$.

\begin{lemma}\label{lem:inner}
For all large $\ell$, $y(R)\ne0$ on a fixed disk and $D(\lambda)=y'(R)/y(R)$ is holomorphic there. Uniformly on a smaller disk,
\[
 D(\lambda)=\frac{L}{\sqrt{\Delta(R)}}(1+o(1)),\qquad
 |\pd_\lambda D|\le CL .
\]
For real $\lambda$ in that disk,
\begin{equation}\label{eq:flux}
 \Ima D(\lambda)=\frac{-K(r_+)}{|y(R)|^2}>0,\qquad
 \log\Ima D(\lambda)=-2L x(R)+O(\log L).
\end{equation}
Logarithms of dimensional quantities in intermediate calculations use fixed units.
\end{lemma}
\begin{proof}
In $x$ the first derivative in the equation for $F$ has coefficient $\coth x$. Removing it gives
\[
 w_{xx}=\left[L^2+\frac{\nu^2-1/4}{x^2}+B(x,\lambda,L)\right]w ,
\]
where
\[
 B=A_\ell-\ell(\ell+1)+\mu^2r^2+a^2\omega^2-2am\omega
 -\frac{K(r)^2/b^2+1/4}{\sinh^2x}-\frac{\nu^2-1/4}{x^2}.
\]
The poles cancel since $K(r)-K(r_+)=O(x^2)$ and $\sinh^{-2}x=x^{-2}+O(1)$.
Thus $B$ is even and analytic near zero and uniformly bounded up to $x(R)$.
Put $z=Lx$, $Z=Lx(R)$ and $W=L^{1/2+\nu}w(z/L)$. Then
\[
 W''=(1+q+L^{-2}B)W,\qquad q=(\nu^2-1/4)/z^2.
\]
Let $W_0$ solve the same normalized problem without the $B$ term.
We first compare the two solutions near zero. Write $W=z^{1/2+\nu}f$.
Integrating twice with $f(0)=1$ gives
\[
 f(z)=1+\int_0^z\int_0^s (t/s)^{1+2\nu}
 (1+L^{-2}B(t/L,\lambda,L))f(t)\,\dd t\,\dd s .
\]
Take $|\Rea\nu|<1/4$. The power has modulus at most one.
The integral operator contracts uniformly on a short interval, with holomorphic dependence by iteration.
Differentiation and ordinary continuation give uniform convergence of the data at one to those of $W_0$.

Why must $W_0$ contain a growing solution? At $\lambda=0$ the horizon carries nonzero current, whereas a decaying solution carries none.
To quantify this, construct the decaying solution on $[d,\infty)$ by
\[
 v(z)=e^{-z}+\int_z^\infty \sinh(t-z)q(t)v(t)\,\dd t .
\]
The integral operator has norm $O(1/d)$ in $\sup e^z|v|$.
For large fixed $d$, the equation and its derivative give $e^z(v,v')=(1,-1)+O(1/z)$.
Hence $v$ never vanishes there. The independent solution $u=2v\int_d^z v(t)^{-2}\,\dd t$ satisfies
$e^{-z}(u,u')=(1,1)+O(1/z)$ by integrating $e^{2t}(1+O(1/t))$.
At $\lambda=0$, $v$ is real and $\Ima(\overline W_0 W_0')=\Ima\nu\ne0$ by the expansion at zero and current conservation.
Thus the coefficient $c_\nu$ of $u$ in $W_0$ stays bounded away from zero on a smaller closed disk by continuity.

On $[1,Z]$ the propagator for $W''=W$ has norm $e^{z-t}$ for $z\ge t$.
After weighting both components by $e^{-z}$, the perturbation has integral norm bounded by $\int_1^Z(|q|+C_R/L^2)\,\dd z=O(1)$.
Gronwall first bounds the weighted solution, then bounds the weighted difference from $W_0$ by $O(Z/L^2)$ plus a constant times the initial difference.
Consequently $e^{-Z}(W,W')(Z)=(c_\nu,c_\nu)+o(1)$ uniformly.
Since $y=b\sqrt{\sinh x}\,w$ and $dx/dr=1/\sqrt\Delta$, this proves the logarithmic derivative assertion and the size of $|y(R)|$. The derivative bound follows by Cauchy's estimate.

For real frequencies $\Ima(\bar y y')=\Delta\Ima(\bar F F')$ is constant. The horizon normalization gives $|F|\to1$ and the constant is $-K(r_+)$, positive since $m\oh>\mu$ and the disk is small. This proves \eqref{eq:flux}.
\end{proof}

\section{A bound state on the outer interval}

The equation on $[R,\infty)$ becomes
\begin{align}
 -y''+U(r,\lambda)y&=\lambda y,\qquad y'(R)=D(\lambda)y(R),\label{eq:outer}\\
 U(r,\lambda)&=\lambda+
 \frac{\mu^2 r^2+a^2\omega^2-2am\omega+A_\ell}{\Delta}
 -\frac{K^2+b^2}{\Delta^2} .\label{eq:U}
\end{align}
The $-b^2/\Delta^2$ term comes from differentiating $\sqrt{\Delta}$. Expansion of the rational coefficients, uniformly on our disk, gives
\begin{align}
 U_0:=U(r,0)&=\frac{L^2}{r^2}-\frac{2\alpha}{r}
       +O\left(\frac{L^2}{r^3}+\frac{1}{r^2}\right),&
 |\pd_\lambda U(r,\lambda)|&\le C/r .\label{eq:pot}
\end{align}
In fact the first inverse power is $-2M(2\omega^2-\mu^2)/r$. We take $R$ so large and then $L$ so large that
$U_0\ge \tfrac34 L^2/r^2-C/r$.

Let $H$ be the real self-adjoint operator with quadratic form on $H^1([R,\infty))$
\[
 h[y]=\int_R^\infty (|y'|^2+U_0|y|^2)\,\dd r+d|y(R)|^2,
 \qquad d=\Rea D(0).
\]
The plus sign gives the boundary condition $y'(R)=d y(R)$. The essential spectrum is $[0,\infty)$ by compactness of the decaying potential relative to the half-line Laplacian and the finite-rank resolvent change of boundary condition. For fixed $C_0$ sufficiently large, $B_H=H+C_0/L^2$ satisfies
\begin{equation}\label{eq:coercive}
 \|B_H^{1/2}y\|^2\ge c\left(\|y'\|^2+L^2\|y/r\|^2+
 L^{-2}\|y\|^2+L|y(R)|^2\right).
\end{equation}
This follows from $C/r\le L^2/(4r^2)+C^2/L^2$ and Lemma~\ref{lem:inner}.

\begin{lemma}\label{lem:well}
The two lowest eigenvalues are simple and satisfy
\[
 E_j=-\alpha^2 L^{-2}+(2j+1)\alpha^2 L^{-3}+o(L^{-3}),\qquad j=0,1 .
\]
\end{lemma}
\begin{proof}
Scale $r=L^2 x/\alpha$, put $h_0=L^{-1}$ and multiply $H$ by $L^2/\alpha^2$. After the unitary dilation the kinetic term is $-h_0^2\pd_x^2$. The potential on fixed compact subintervals of $(0,\infty)$ is
\[
 W_L(x)=W(x)+O(h_0^2),\qquad W(x)=x^{-2}-2x^{-1}=-1+(1-1/x)^2 .
\]
On the entire interval it is bounded below by $3/(4x^2)-C'/x$. Consequently, outside any fixed neighborhood of $1$, $W_L\ge-1+c$ for some $c>0$ and large $L$. This follows first near zero and infinity from the global estimate, then on the remaining compact set from uniform convergence. The endpoint form is nonnegative.

For the upper bounds use the first two oscillator functions for $-\pd_z^2+z^2$, with $z=(x-1)/\sqrt{h_0}$, cut off in a fixed small neighborhood of one. The Taylor remainder is $O(|x-1|^3+h_0^2)$, giving $o(h_0)$ in all matrix entries by Gaussian decay. The min--max principle gives the first two upper bounds $-1+(2j+1)h_0+o(h_0)$, and hence two negative eigenvalues.

For a lower bound take $0<\delta<1$ and a smooth partition $\chi^2+\xi^2=1$, with $\chi=1$ near one and supported where $W+1\ge (1-\delta)(x-1)^2$. The localization error is at most $C_\delta h_0^2\|y\|^2$ by expanding the two derivative squares. Extend $\chi y$ by zero to the line. For index $j$ impose orthogonality of this product to the first $j$ eigenfunctions of the oscillator with potential $(1-\delta)(x-1)^2$ and kinetic coefficient $h_0^2$. These are at most $j$ conditions. After adding one to the operator, the localized lower bounds are $(2j+1)\sqrt{1-\delta}\,h_0-O_\delta(h_0^2)$ on the first piece and $c_\delta>0$ on the second. Let $h_0$ go to zero and then $\delta$ to zero. Scaling back proves the claim. Simplicity follows from uniqueness at the regular left endpoint.
\end{proof}

\section{The complex frequency and its sign}

\begin{proof}[Proof of Theorem~\ref{thm:linear}]
Use the form perturbation
\[
 q_\lambda[y,z]=\int_R^\infty (U(r,\lambda)-U_0)y\bar z\,\dd r
                  +(D(\lambda)-d)y(R)\overline{z(R)} .
\]
For $|\lambda|\le C_1/L^2$ with any fixed large $C_1$, its norm relative to $B_H$ is $O(L^{-2})$. Indeed $\int |y|^2/r\le\|y/r\|\|y\|$ is bounded by $C\|B_H^{1/2}y\|^2$ and $|D(\lambda)-d|\le CL|\lambda|+O(e^{-cL})$. Apply \eqref{eq:coercive} and the analogous bilinear estimates.

Conjugate the form of $H-\lambda+q_\lambda$ by $B_H^{-1/2}$ on both sides, giving a bounded analytic operator on $L^2$. Write it as
\[
 I-(\lambda+C_0/L^2)B_H^{-1}+Q_\lambda,\qquad
 \|Q_\lambda\|\le C L^{-2}.
\]
Split off the normalized ground state. On its orthogonal complement the inverse of the first two terms has norm at most $CL$ for $|\lambda-E_0|\le\alpha^2/(2L^3)$ by Lemma~\ref{lem:well} and the spectral theorem. The complementary block stays invertible by a Neumann series. Its Schur complement on the ground state is
\[
 \frac{E_0-\lambda}{E_0+C_0/L^2}+O(L^{-2}),
\]
since the off-diagonal product is $O(L^{-3})$. On the boundary of this disk the first term has size comparable to $L^{-1}$. Rouch\'e's theorem gives one zero inside, with $\lambda=E_0+O(L^{-4})$. Undoing the bounded-form reduction gives a nonzero $H^1$ solution of \eqref{eq:outer} with this $\lambda$. Indeed the range of $B_H^{-1/2}$ is the form domain, so all form tests are obtained. Ordinary regularity and integration by parts give the equation and the stated boundary condition.

Normalize $\|y\|=1$. Taking the real part of the form equation and absorbing the perturbation gives $\|B_H^{1/2}y\|^2\le C L^{-2}$. In particular
\begin{equation}\label{eq:tiny}
 |y(R)|^2\le C L^{-3},\qquad \int_R^\infty |y|^2/r\,\dd r\le C L^{-2}.
\end{equation}
Write $\lambda=x_0+i\beta$. The imaginary part is exactly
\[
 \begin{aligned}
 \beta&=\Ima D(x_0)|y(R)|^2+
 \Ima(D(\lambda)-D(x_0))|y(R)|^2\\
 &\quad+\int_R^\infty \Ima(U(r,\lambda)-U(r,x_0))|y|^2\,\dd r .
 \end{aligned}
\]
The last two terms are bounded in absolute value by $CL^{-2}|\beta|$ by \eqref{eq:pot}, \eqref{eq:tiny} and Lemma~\ref{lem:inner}. The first is strictly positive, since a vanishing boundary value would also give a vanishing derivative. Thus
\begin{equation}\label{eq:sign}
 \beta=(1+O(L^{-2}))\,\Ima D(x_0)|y(R)|^2>0 .
\end{equation}
This is the step which would fail with an additive error of any fixed inverse power. Since $\beta=2\Rea\omega\,\Ima\omega$, the mode grows. The logarithmic derivatives agree, so scaling the inner solution gives a single smooth ingoing mode.

Here are detailed size estimates to establish the last limit in \eqref{eq:freq}. Renormalize the solution to $Y(R)=1$, and write $P=U(r,\lambda)-\lambda$, so $Y''=P Y$. We show
\begin{equation}\label{eq:growth}
 \lim_{L\to\infty}\frac{\log\|Y\|_{L^2(R,\infty)}}{L\log L}=2.
\end{equation}
Fix a small $\delta>0$. By \eqref{eq:pot}, on $A\le r\le d_0 L^2$, with $A$ sufficiently large and $d_0$ sufficiently small depending on $\delta$,
\[
 \Rea P\ge(1-\delta)L^2/r^2,\qquad |P|\le(1+\delta)L^2/r^2 .
\]
On $[R,A]$, $\Rea P>0$ for large $L$ and $|P|\le C L^2/r^2$. Since $\Rea Y'(R)>0$, the modulus $f=|Y|$ is increasing up to $d_0 L^2$. Indeed away from zeros $f''\ge(\Rea P)f$ by differentiation, which prevents the first zero. On $[A,d_0 L^2]$ compare to the solution of $v''=(1-\delta)L^2v/r^2$ with $v(A)=1$, $v'(A)=0$. The Volterra formula with nonnegative kernel gives $f\ge v$. The coefficient of $(r/A)^{p_+}$ in $v$ is $-p_-/(p_+-p_-)$, bounded below, where $p_\pm(p_\pm-1)=(1-\delta)L^2$, $p_-<0<p_+$. The other coefficient is positive. Integration on the last half of this interval gives a lower limit at least $2\sqrt{1-\delta}$.

For the upper bound put $z=\log r$ and use the vector $(Y,rY'/L)$. Its $z$ derivative is given by the matrix with rows $(0,L)$ and $(r^2P/L,1)$. Its Euclidean operator norm is at most $(1+\delta)L+1$ on the middle interval and $C_{\delta,B}L$ on $[R,A]$ and $[d_0L^2,BL^2]$ for any fixed large $B$. The latter two intervals have bounded logarithmic lengths. The initial vector is bounded. Integration therefore gives the upper limit $2(1+\delta)$ through $BL^2$, also for the $L^2$ norm since a polynomial factor has no effect.

On $r\ge BL^2$, $\Rea P\ge c/L^2$ by the frequency estimate and \eqref{eq:pot}. There $|Y|^2$ tends to zero by $H^1$ and satisfies $(|Y|^2)''\ge 2c L^{-2}|Y|^2$. Comparison with the decreasing exponential with the same left value bounds the remaining squared norm by $CL |Y(BL^2)|^2$. It gives exponential decay of $Y$, and the equation and integration give the same for every derivative at fixed $L$. Letting $\delta\downarrow0$ proves \eqref{eq:growth}. Combining it with \eqref{eq:sign}, $|y(R)|=\|Y\|^{-1}$ and \eqref{eq:flux} proves the logarithmic limit. For large $L$ even the decay rate furnished by this comparison, of order $1/L$, exceeds $\gamma=\Ima\omega$. This last fact will allow a change of time at infinity. Frequencies are distinct along an infinite subsequence since they approach the real mass threshold from the open upper half-plane.
\end{proof}

\section{Forced equations at positive growth rates}\label{sec:inverse}

\subsection{Two choices of time}
We now fix a mode from Theorem~\ref{thm:linear} with $L$ sufficiently large. Write $s_1=-i\omega=\gamma-i\omega_R$. We will solve forced equations with time dependence a polynomial times $e^{st_*}$, $\Rea s>0$. Use the time $t_*$ of \cite[\S3]{AHW}, equal to $v=t+r_*$ near and across the horizon and $t-r_*$ near infinity, with a smooth intervening change depending only on $r$. Use their regularized azimuth, equal to $\ph_*$ near the horizon and $\ph$ near infinity. The physical evolution time $\tau$ is $v-r$ near and across the future horizon, and $t$ up to a constant far away. In the exterior take $\dd\tau=\dd t+\chi(r)(r_*'-1)\dd r$ with $0\le\chi\le1$ cutting off from one to zero. The covector $\dd(v-r)$ has squared norm $-1-2Mr/\Sigma$ and $\dd t$ is timelike outside. Convexity gives the asserted uniform slicing. We have $t_*=\tau+F_*(r)$ with $F_*$ smooth on $X$ and equal to $-r_*+$constant at infinity.

At infinity use asymptotically Cartesian tensor components in the stationary coframe $\dd t,\dd(r\omega_{\mathbb S^2})$, where $\omega_{\mathbb S^2}$ is the unit radial vector. This coframe is related to the scattering coframe with $\dd t_*$ by a smooth invertible matrix up to $1/r=0$. Say $f=O_b(r^{-p})$ if all products of $r\pd_r$ and smooth sphere derivatives have this bound on $f$. Let $\cA_p$ mean smooth up to the inner boundary with $O_b(r^{-p+\epsilon})$ for every $\epsilon>0$, and let $\cS$ require every power of decay. By the last paragraph of Section 4 the scalar mode has coefficient in $\cS$ in $t_*$ time. Indeed the conversion at infinity multiplies the $t$ coefficient by $e^{s_1r_*}$.

\subsection{Published linear inputs}
Use the wave gauge one-form
\[
 C_\mu(g)=g_{\mu\nu}g^{\rho\sigma}
 \big(\Gamma^\nu_{\rho\sigma}(g)-\Gamma^\nu_{\rho\sigma}(\gk)\big).
\]
It is $\Upsilon(g;\gk)$ in \cite[Definition 7.4]{AHW}, by expanding the trace reversal and divergence with negative divergence convention. Subtract $\nabla_{(\mu}C_{\nu)}$ from Ricci, where parentheses include the factor $1/2$. Let $\cL$ be twice the linearization of this reduced Ricci tensor at $\gk$. Its principal part is $-\Box_{\gk}$ componentwise and it is the gauge-fixed operator of \cite{AHW} up to an immaterial overall convention for sign. Write $\widehat P(s)=e^{-st_*}P e^{st_*}$ on stationary coefficients.

For clarity, the gauge variation is $DC(h)_i=\nabla^j h_{ij}-\tfrac12\nabla_i\tr h$, so in the notation of that paper the operator is $2(D\Ric+\delta^*\delta G)$, with $G$ trace reversal. Reversing the background signature reverses the common overall sign of the linear wave operators and leaves the spaces and isomorphisms unchanged.

\subsection{The three massless inverses}
We quote Andersson, H\"afner and Whiting \cite{AHW} (arXiv:2207.12952v1, pp.~29, 31 and 44, CC BY 4.0). The theorem numbers refer to that version.
In these quotations $m$ denotes Sobolev order, not azimuthal number.

\begin{quotation}
\noindent\textbf{Theorem 4.7(1).}
For $\Im\sigma\geq 0$, $\sigma\neq 0$, the operator
\[
\widehat{\Box_{g_b,0}}(\sigma)\colon
\{u\in\bar H_{\mathrm b}^{m,q}(X):
\widehat{\Box_{g_b,0}}(\sigma)u\in
\bar H_{\mathrm b}^{m-1,q+2}(X)\}
\to\bar H_{\mathrm b}^{m-1,q+2}(X)
\]
is invertible when $m>\tfrac12$, $q<-\tfrac12$, and $m+q>-\tfrac12$.

\noindent\textbf{Theorem 5.1(1).}
Consider $\Box_{g_b,1}$ acting on $1$-forms. There exists $m_1>0$ with the following property.

For $\Im\sigma\geq 0$, $\sigma\neq 0$, the operator
\begin{multline*}
\widehat{\Box_{g_b,1}}(\sigma)\colon
\big\{\omega\in\bar H_{\mathrm b}^{m,q}(X;\widetilde{{}^{\mathrm{sc}}T}{}^*X):\\
\widehat{\Box_{g_b,1}}(\sigma)\omega\in
\bar H_{\mathrm b}^{m-1,q+2}(X;\widetilde{{}^{\mathrm{sc}}T}{}^*X)\big\}\\
\to\bar H_{\mathrm b}^{m-1,q+2}(X;\widetilde{{}^{\mathrm{sc}}T}{}^*X)
\end{multline*}
is invertible when $m>m_1$, $q<-\tfrac12$, $m+q>-\tfrac12$.

\noindent\textbf{Theorem 7.5(1).}
Let $\mathfrak a\mathfrak m\neq 0$ and $m_2$ as in Theorem 7.1.

For $\Im\sigma\geq 0$, $\sigma\neq 0$, the operator
\begin{multline*}
\widehat{L_{g_b}}(\sigma)\colon
\big\{\omega\in\bar H_{\mathrm b}^{m,q}(X;S^2\widetilde{{}^{\mathrm{sc}}T}{}^*X):\\
\widehat{L_{g_b}}(\sigma)\omega\in
\bar H_{\mathrm b}^{m-1,q+2}(X;S^2\widetilde{{}^{\mathrm{sc}}T}{}^*X)\big\}\\
\to\bar H_{\mathrm b}^{m-1,q+2}(X;S^2\widetilde{{}^{\mathrm{sc}}T}{}^*X)
\end{multline*}
is invertible when $m>m_2$, $q<-\tfrac12$, $m+q>-\tfrac12$.
\end{quotation}

Here $\mathfrak a\mathfrak m=aM\ne0$ since $0<|a|<M$.
Theorem 7.1 of \cite{AHW} supplies a finite regularity threshold $m_2$ for this background. We need no numerical bound on it.
Their $e^{-i\sigma t_*}$ equals $e^{st_*}$ for $\sigma=is$, so $\Im\sigma=\Rea s>0$.
Take any integer $k>\max(5,m_1,m_2)$ and $q=-1$. Then $q<-1/2$ and $k+q>-1/2$.
The extended scattering cotangent bundle has frame $\dd t_*,\dd x^i$ near infinity, with Cartesian spatial coordinates.
Replacing $\dd t_*$ by $\dd t$ there changes the frame by a smooth invertible matrix up to $1/r=0$.
The one-form wave agrees up to sign with the connection wave since Kerr is Ricci flat.
For the tensor operator, write $G$ for trace reversal and $\delta$ for negative divergence.
Varying the Christoffel symbols gives
\[
 (DC)h=\nabla^\alpha h_{\alpha\cdot}-\tfrac12\dd\tr_{\gk}h=-\delta Gh .
\]
Thus $\cL=2(D\Ric+\delta^*\delta G)$ in our signature, as in \cite[Section 7]{AHW} after the overall sign change.
For all three operators we obtain isomorphisms
\begin{equation}\label{eq:AHW}
 \{u\in\bar H_b^{k,q}:\widehat P(s)u\in\bar H_b^{k-1,q+2}\}
 \longrightarrow \bar H_b^{k-1,q+2}.
\end{equation}
The bar allows extension across $r=r_0$ with no trace restriction. The measure near infinity is comparable to $r^2\dd r\,\dd\omega_{\mathbb S^2}$ and the weight requires $r^q u$ and its indicated $b$ derivatives in $L^2$. The restriction on $r_0$ is precisely $r_-<r_0<r_+$. In particular smooth compactly supported sources (possibly meeting the inner boundary) give solutions in all these domain spaces by uniqueness. The same holds for sources in all the indicated target spaces. No bound as $|s|\to\infty$ or $\Rea s\downarrow0$ is used.

\begin{lemma}[Metric sources]\label{lem:metric}
For $\Rea s>0$, any polynomial in $t_*$ with coefficients in $\cA_2$, multiplied by $e^{st_*}$, has a particular solution for $\cL$ of the same type with coefficients in $\cA_1$. A homogeneous one-form wave of this polynomial-exponential type with coefficients in $\cA_1$ is zero.
\end{lemma}
\begin{proof}
Up to sign the stationary metric operator in the stated coframe is
\begin{equation}\label{eq:transport}
 2s(\pd_r+1/r)+r^{-2} B_s(r^{-1},r\pd_r,\pd_\theta,\pd_\ph)
\end{equation}
near infinity, with smooth coefficients in angular charts and order at most two. To check the leading terms, $\gk^{-1}(\dd t_*,\dd t_*)=a^2\sin^2\theta/\Sigma$, $\gk^{-1}(\dd t_*,\dd r)=-(r^2+a^2)/\Sigma$, and $\Box_{\gk}t_*=-2r/\Sigma$. The spatial second derivatives are $r^{-2}$ times $b$ operators, and the mixed azimuthal term is $O(r^{-3})$. In Cartesian components the connection is $O_b(r^{-2})$ and curvature $O_b(r^{-3})$. These facts give \eqref{eq:transport}, with the displayed sign for $-\Box$. The same expansion holds after parameter differentiation, differentiating the displayed terms.

The target weight is $q+2=1$. Even a cutoff of $f=r^{-2}$ fails its zeroth order test $\int r^4|f|^2\,\dd r<\infty$.
The transport equation for this example gives $\log(r/R')/(2sr)$, which explains the small loss in $\cA_1$.
For general $f\in\cA_2$, subtract the image of a cutoff of
\[
 u_0(r,\theta,\ph)=\frac1{2sr}\int_{R'}^r t f(t,\theta,\ph)\,\dd t
\]
with the corresponding sign and $R'$ large.
The integral is $O(r^\eps)$ for every $\eps>0$, also after angular differentiation.
Applying $r\pd_r$ to the integral gives $r^2f$, with the same bounds under further $b$ derivatives.
Thus $u_0\in\cA_1$. The transport term cancels $f$ near infinity, leaving a residual in $\cA_3$.
For $0<\eps<1/2$ its squared target norms converge by comparison with $\int_{R'}^\infty r^{-2+2\eps}\,\dd r$.

The correction $u_1$ from \eqref{eq:AHW} has all $b$ orders at weight $-1$.
The weighted measure on unit cylinders in $\log r$ is comparable to $r\,\dd\log r\,\dd\omega_{\mathbb S^2}$.
Sobolev embedding gives $u_1=O_b(r^{-1/2})$.
Formula \eqref{eq:transport} now gives $\pd_r(ru_1)=O_b(r^{-3/2})$.
Integration after angular differentiation bounds $ru_1$, and the equation bounds each further radial $b$ derivative.
Thus $u_1=O_b(r^{-1})$.

Solve downwards in polynomial degree since every positive $s$ derivative of \eqref{eq:transport} sends $\cA_1$ into $\cA_2$.
For the homogeneous one-form equation the top coefficient has zero stationary image.
Its domain norm converges by the same integral $\int_{R'}^\infty r^{-2+2\eps}\,\dd r$.
Injectivity kills this coefficient and then each lower one.
\end{proof}

\subsection{The massive inverse, including resonances}

\begin{lemma}\label{lem:massive}
For $P=-\Box_{\gk}+\mu^2$, every source $e^{st_*}p(t_*)$, $\Rea s>0$, with $p$ a polynomial with coefficients in $\cS$, has a particular solution $e^{st_*}q(t_*)$ with $q$ a polynomial with coefficients in $\cS$. Its degree may increase.
\end{lemma}
\begin{proof}
We give the functional analysis because replacing the massless operator by a massive one at infinity is not a compact perturbation on the spaces of \eqref{eq:AHW}.

\paragraph{Fredholm spaces.}
Fix an integer $k\ge 5$ above all the thresholds in \eqref{eq:AHW}. Use ordinary spatial Sobolev spaces, defined by extension at the inner edge. Take
\[
 \cY=H^{k-1}(X),\qquad
 \cX=\{u\in H^k(X):\widehat P(s)u\in H^{k-1}(X)\}
\]
with graph norm. This space is independent of $s$ since the differences have at most one spatial derivative with bounded smooth coefficients. The pencil is analytic. On the far end, $\cX$ has $H^{k+1}$ control by ordinary uniform ellipticity, using a slightly larger end for the estimate.

On this end in Euclidean coordinates the operator is
\[
 -\Delta_{\R^3}+2s\pd_r+\mu^2+
   \sum_{|j|\le2} e_j(x,s)\pd_x^j,\qquad e_j=O_b(r^{-1}).
\]
This follows by the same computation as \eqref{eq:transport}, keeping the Euclidean Laplacian. For each fixed $s$ take a large sphere and impose Dirichlet data zero there for this auxiliary exterior problem. Multiplication of the form by $\bar s/|s|$ gives real part bounded below by
\[
 \frac{\Rea s}{|s|}(\|\nabla u\|_2^2+\mu^2\|u\|_2^2)
   -\frac{C_s}{R'}\|u\|_{H^1}^2
\]
on $r>R'$. The real part of the drift after rotation uses $\divg\pd_r=2/r$. The errors follow by one integration by parts for the second derivatives. Choose $R'$ sufficiently large. Lax--Milgram and elliptic boundary regularity give an inverse from $H^{k-1}$ to $H^{k+1}$ with zero Dirichlet trace. The same works in a neighborhood of $s$ with fixed rotation.

For clarity, paste this inverse $G_f$ to the massless inverse $G_n$ from \eqref{eq:AHW} at the same parameter. Choose $\chi_n+\chi_f=1$ with $\chi_n=1$ through a large sphere beyond $R'$ and compactly supported, and slightly enlarged cutoffs $\widetilde\chi_i$ equal to one on $\supp\chi_i$, the far cutoff vanishing near $R'$. All transitions lie in a bounded elliptic annulus. Then
\[
 G=\widetilde\chi_n G_n\chi_n+\widetilde\chi_f G_f\chi_f
\]
is bounded $\cY\to\cX$. In $\widehat P G-I$ the near mass term is compact by $H^k$ control on a compact set and Rellich. Cutoff commutators are first order in a region with local $H^{k+1}$ control and are also compact into $\cY$. In $G\widehat P-I$ commute the input cutoffs through the operators. The mass error on the near piece and the commutators are compact from $\cX$ into $H^{k-1}$ on compact supports by exactly these embeddings. Applying the localized inverses gives compact errors into $\cX$. This proves Fredholmness throughout the right half-plane.

\paragraph{An invertible point.}
Take $s$ real, large and positive. In $\tau$ time the forward Cauchy evolution $S(t)$ for the massive equation is bounded by $C_k e^{C_k t}$ on $H^k\oplus H^{k-1}$ for $t\ge0$. This elementary hyperbolic estimate uses the strictly outgoing inner edge, as detailed in Section~\ref{sec:energy}. Thus a homogeneous kernel element in $t_*$ would yield a finite-energy mode in $\tau$ by multiplication by $e^{s F_*}$ and is zero. For smooth compactly supported inhomogeneity in $t_*$ first solve in $\tau$ with the transformed source. In first-order-in-time form with generator $\mathcal G$ this uses
\[
 (s-\mathcal G)^{-1}f=\int_0^\infty e^{-st} S(t)f\,\dd t .
\]
Here the first component of the source is zero, and the second is the transformed forcing divided by the coefficient of $\pd_\tau^2$. Differentiation in the distributional sense, or the semigroup resolvent formula, gives the stationary equation in $\tau$ with solution in $H^k$.

To convert back one needs control of a \emph{growing} spatial factor. Beyond the source take a still larger exterior sphere. In $t_*$ solve the homogeneous exterior Dirichlet problem there with the converted boundary value, by extending that trace with a compact collar and using the coercive inverse just proved. The trace is smooth by interior ellipticity. On multiplication by $e^{s F_*}$ the new solution has finite $H^1$ norm in $\tau$. It coincides with the old one by exterior Dirichlet uniqueness in $\tau$, since there the operator is $-\Delta_{\R^3}+(s^2+\mu^2)$ up to coefficients tending to zero at fixed $s$. Thus the converted solution belongs to $\cX$. The range contains a dense subset and is closed, proving invertibility.

\paragraph{Laurent coefficients.}
Analytic Fredholm theory now gives a meromorphic inverse on $\Rea s>0$. For a pure term $e^{s t_*} t_*^j f$ with $f\in\cS$, take
\begin{equation}\label{eq:residue}
 \frac{j!}{2\pi i}\int_{|z-s|=\epsilon}
       \frac{e^{z t_*}\widehat P(z)^{-1} f}{(z-s)^{j+1}}\,\dd z
\end{equation}
with positive orientation and no other pole on or inside the circle.
Applying $P$ cancels the inverse and gives the desired source by Cauchy's formula.
To see the effect of resonance, write the Laurent series of the inverse as $\sum_{n=-p}^\infty B_n(z-s)^n$, taking $p=0$ at regular points.
Then \eqref{eq:residue} equals
\[
 e^{st_*}j!\sum_{n=-p}^{j}\frac{t_*^{j-n}}{(j-n)!}B_n f .
\]
For instance the mode of Theorem~\ref{thm:linear} gives a pole at $s_1$.
Its decay rate exceeds $\Rea s_1$, so the converted profile lies in the graph domain and gives a nonzero kernel element.
A removable inverse would invert the pencil there by continuity.
At any pole, density gives a smooth compactly supported $f$ with $B_{-p}f\ne0$.
For this source the polynomial has degree exactly $j+p$. We cannot discard the principal part.

We need uniform regularity on the integration circle, not estimates at its center.
At every higher integer order the same Fredholm argument applies.
The index is zero by invertibility at a sufficiently large real parameter, which can depend on the order.
On the circle the higher kernel embeds in the zero kernel at the original order.
Thus the higher inverse exists there and agrees with the original inverse by uniqueness.
At each order the massive pencil acts between fixed spaces, so continuity bounds the inverse on the compact circle.

For spatial decay put $u=\widehat P(z)^{-1}f$ and induct on the integer weight $N\ge1$.
Multiply by an exterior cutoff and by
\[
 w_\eta=\frac{\ang r\rang^N}{(1+\eta\ang r\rang)^N},\qquad 0<\eta\le1.
\]
Every spatial derivative of positive order $j$ costs at most $C_{N,j}\ang r\rang^{N-1}$, uniformly in $\eta$.
The commutator therefore needs at most one derivative of $u$ at weight $N-1$.
Terms from the cutoff need only the unweighted estimates on a fixed annulus.
The exterior Dirichlet inverse gains two derivatives, so the induction gives every Sobolev order uniformly in $\eta$.
The exterior estimates persist on a neighborhood of each parameter by strict coercivity and ellipticity.
A finite cover suffices for the circle.
Passing to the limit on increasing compact subsets gives all polynomial weights.
Sobolev embedding and the contour formula now give $\cS$ for each coefficient. Summation proves the lemma.
\end{proof}

\section{An expansion solving all the equations}

Write $h=g-\gk$. The reduced system is
\begin{equation}\label{eq:reduced}
 \Ric(g)-\nabla_{(\cdot}C_{\cdot)}=\dd\phi\otimes\dd\phi+V(\phi)g,
 \qquad -\Box_g\phi+V'(\phi)=0 .
\end{equation}
Its linearization at $(h,\phi)=(0,0)$, after doubling the first equation, is $\cL\oplus P$. This follows from the variation of the Christoffel symbols and $V(0)=V'(0)=0$. In particular, there is no linear metric source from the scalar. The principal part of the reduced system is diagonal, with the metric wave principal part on every component.

Introduce a formal real amplitude $z$ and look for
\begin{equation}\label{eq:series}
 (h,\phi)\sim\sum_{n\ge1} z^n (h_n,\phi_n),\qquad
 h_1=0,\qquad \phi_1=\phi_{\rm lin}.
\end{equation}
We take the real part of the mode in Section 4, with any nonzero complex constant multiplier. We may group all terms at order $n$ as finite sums of
\begin{equation}\label{eq:form}
 e^{s t_*} p(t_*),\qquad
 s=j s_1+(n-j)\bar s_1,\quad 0\le j\le n,\quad
 \Rea s=n\gamma ,
\end{equation}
with coefficients in $\cA_1$ for the metric and $\cS$ for the field. No bound on polynomial degrees as $n$ increases is needed.

\begin{lemma}\label{lem:formal}
Coefficients of this form can be chosen so \eqref{eq:reduced} and $C(g)=0$ hold to all orders in $z$.
\end{lemma}
\begin{proof}
At order $n\ge2$, form the source from terms of lower order using Taylor coefficients at zero. Smoothness suffices. Each term in the first source contains at least two perturbation factors with derivatives allowed. The background components and all fixed-order derivatives are bounded in the chosen frames. Spatial differentiation at fixed $t_*$ preserves the claimed decay, as do conversion to derivatives at fixed $t$ and time derivatives. The first source thus has coefficients in $\cA_2$. Every term of the scalar source contains a field factor with derivatives allowed, giving $\cS$. Addition of exponents gives exactly the list in \eqref{eq:form}. Lemmas~\ref{lem:metric} and \ref{lem:massive} solve at that order. Take conjugate choices in conjugate pairs, or take the real part at each order.

To recover the gauge, trace reverse the first equation and use the contracted Bianchi identity. The divergence of the scalar stress is $(\Box_g\phi-V'(\phi))\dd\phi$. The divergence of the trace-reversed symmetric derivative is half the one-form wave with the Ricci term, so
\begin{equation}\label{eq:gauge}
 \nabla^\alpha\nabla_\alpha C_\beta+\Ric_\beta{}^\alpha C_\alpha=0 .
\end{equation}
The identity holds formally as well. If $n$ is the first nonzero order in $C$, its coefficient solves the homogeneous one-form wave on the Ricci-flat background and is of type \eqref{eq:form} in $\cA_1$. Distinct exponential polynomials are independent, for example by applying products of $\pd_{t_*}-s$ to kill all but one exponent. Lemma~\ref{lem:metric} forces this coefficient to vanish, a contradiction.
\end{proof}

\subsection{Realizing the expansion by a smooth approximate solution}

Set $z=1$ and change to $\tau$. Fix $\eta$ with $0<\eta<\gamma$. On $\tau\le0$, each term and any finite set of derivatives satisfy
\begin{equation}\label{eq:poly}
 \|(h_n,\phi_n)\|_{k,\eta}(\tau)
 \le C_{n,k}(1+|\tau|)^{d_n} e^{n\gamma\tau}.
\end{equation}
Indeed $e^{sF_*}$ supplies $e^{-n\gamma r_*}$ times a constant on the end, dominating spatial powers from $p(\tau+F_*)$. All fields in these estimates are in regular stationary frames.

Take a smooth cutoff $\chi$ equal to one on $(-\infty,-1]$ and zero on $[0,\infty)$. Keep the leading term unchanged and for $n\ge2$ multiply the $n$th term by $\chi(\tau+T_n)$, with $T_n$ increasing to infinity. By \eqref{eq:poly} choose $T_n$ so the resulting term in every norm $k\le n$ is at most $2^{-n}e^{(n-1/4)\gamma\tau}$, including all derivatives hitting the cutoff. The sum $U_a=(h_a,\phi_a)$ is locally finite in time. Through any order $N$ it has the asserted uncut expansion with error $O_{N,k}(e^{(N+1/2)\gamma\tau})$ as $\tau\to-\infty$ in every norm. For $k>N$ the finitely many extra terms before the bound applies are controlled directly by \eqref{eq:poly}.

Call a quantity flat in the past if in every indicated norm it is $O_{k,A}(e^{A\tau})$ for every $A>0$ as $\tau\to-\infty$. The reduced residual $F_a$ and gauge $C(\gk+h_a)$ are flat. To see this, truncate at any order, use the expansion with two additional derivatives, and Taylor expand the smooth coefficients through that order. The discarded products have the required bounds by the Sobolev product estimate with the exponential weight placed on one factor. The Taylor coefficients through the retained order cancel by Lemma~\ref{lem:formal}. This reasoning only uses smoothness on a small neighborhood where $\gk+h_a$ is Lorentzian. We restrict henceforth to a sufficiently early past interval.

\section{Eliminating the error in the past}\label{sec:energy}

We include details on the time direction, the inner edge and derivative counts. Working on $X$ avoids any backward initial-boundary problem at a black-hole horizon.

\begin{proposition}\label{prop:flat}
On $(-\infty,\tau_0]\times X$ for some $\tau_0<0$, there is a smooth exact solution $U=(g-\gk,\phi)$ of \eqref{eq:system} with $U-U_a$ flat in the past.
\end{proposition}
\begin{proof}
Use the reduced system in $\tau$ coordinates. Denote $W=U-U_a$. With $G=\gk+h_a+W_g$, where $W_g$ is the metric component, its equation has the form
\begin{equation}\label{eq:error}
 G^{\alpha\beta}\pd_\alpha\pd_\beta W
   = Q(x,U_a,\pd U_a,\pd^2 U_a,W,\pd W)+F ,
 \qquad Q(\ldots,0,0)=0 .
\end{equation}
Here $F$ is flat. This is obtained by subtraction, moving the difference of inverse metrics times $\pd^2 U_a$ to the right. Reference connections can replace partial derivatives, changing only lower orders. The background coefficients are stationary with all derivatives bounded in uniform charts. We can use a fixed product connection on $\R\times X$ to make estimates globally. While $W$ and its first derivatives are small, the lapse is uniformly bounded above and below, slices are uniformly spacelike, and at $r=r_0$ the covector $\dd r$ has timelike future dual. The same properties hold with $F=0$ in the linear evolution used in Lemma~\ref{lem:massive} on the background.

\paragraph{Forward estimates.}
We first check the boundary sign, including for derivatives normal to the inner edge.
Write the lapse, shift and spatial metric of $G$ as $N,B,h$.
Put $D=\pd_\tau-B^i\pd_i$, $p=N^{-1}DW$ and $q_i=\pd_iW$.
The wave operator has principal part $-N^{-2}D^2+h^{ij}\pd_i\pd_j$.
Thus in each component
\begin{align*}
 DW&=Np, & Dp&=Nh^{ij}\pd_i q_j+L,\\
 Dq_i&=N\pd_i p+(\pd_iN)p+(\pd_iB^j)q_j .
\end{align*}
Here $L$ contains a smooth multiple of $F$ and lower terms vanishing at $(W,p,q)=0$.
Indeed, derivatives of the metric error use only $q$ and $Np+B^iq_i$.
In the convention $\pd_\tau V=A^i\pd_i V+\cdots$ for $V=(W,p,q)$, the symmetrizer is $\operatorname{diag}(1,1,h^{ij})$.
The radial matrix has eigenvalues $B^r$ and $B^r\pm N\sqrt{h^{rr}}$.
At the inner edge $\tau=v-r$, so $g_K^{\tau r}=g_K^{vr}-g_K^{rr}$. Thus
\[
 g_K^{rr}=\Delta/\Sigma<0,\qquad g_K^{\tau r}=(r^2+a^2-\Delta)/\Sigma>0 .
\]
Since $G^{rr}=h^{rr}-(B^r/N)^2$ and $G^{\tau r}=B^r/N^2$, we have $B^r>N\sqrt{h^{rr}}$ there even after small perturbations.
Integration over $r\ge r_0$ subtracts the positive boundary form.
Spatial differentiation preserves the principal matrices, so the sign holds at every order.
An edge outside the horizon fails this test.

Use
\[
 E_k(W)=\|e^{\eta r}W\|_{H^{k+1}}+
              \|e^{\eta r}\pd_\tau W\|_{H^k},\qquad k\ge5.
\]
On an interval $[\tau',\tau'']$ where $E_k(W)\le\delta$ and the approximate solution is bounded and small to order $k+2$, the estimate is
\begin{equation}\label{eq:energy}
 E_k(W)(t)\le C_k e^{C_k(t-\tau')} E_k(W)(\tau')
       +C_k\int_{\tau'}^t e^{C_k(t-v)}
           \|e^{\eta r}F(v)\|_{H^k}\,\dd v .
\end{equation}
Constants here may be enlarged without changing the notation. We recall its derivation. For each spatial derivative of order at most $k$ of $e^{\eta r}W$, use the scalar wave energy tensor with unit mass term, summed in a fixed positive bundle metric, and contract with the future unit normal $n$ of the time slices. Its density is one half the sum of the squared normal derivative, spatial gradient and value. The integral is uniformly equivalent after summation to $E_k^2$. The outgoing flux at the inner edge has nonnegative sign in the energy lost from the slab, by positivity of the wave energy on pairs of future timelike normals. Equivalently the energy current $-T^\alpha{}_\beta n^\beta$ is future causal and points out of $X$ there. No boundary value is used. At infinity use expanding cutoffs and pass by integrability. Differentiating the weight adds bounded lower order coefficients since all positive-order spatial derivatives of $r$ are bounded in the charts. One may first truncate the exponent smoothly at a large radius with uniformly bounded derivatives, and pass to the limit.

The deformation of $n$ costs a bounded multiple of the energy. In the commutator of $k$ spatial derivatives with the principal part, the high derivative terms are bounded in $L^2$ by the sum of a Lipschitz coefficient norm times $\|\pd^2 W\|_{H^{k-1}}$ and the $H^k$ norm of the variable coefficients times $\|\pd^2 W\|_\infty$, distributing the weight on $W$ or the perturbation. For stationary background coefficients use their bounded derivatives directly. To eliminate two time derivatives solve \eqref{eq:error} for $\pd_\tau^2W$ using $-G^{\tau\tau}\ge c>0$. This bounds the weighted $H^{k-1}$ norm of all second derivatives by $C(E_k+\|e^{\eta r}F\|_{H^{k-1}})$ by the product rule and Sobolev embedding. The same product estimates for $Q$ use one factor $W$ or $\pd W$. This gives the energy differential inequality and \eqref{eq:energy}. In particular, for two solutions with the same forcing and bounded $E_k$, subtraction gives the homogeneous estimate at order $k-1$, since the coefficient difference multiplies second derivatives of the second solution. These are the usual quasilinear wave estimates \cite{Taylor,CB}. The linear background estimate with $\eta=0$ follows in the same way, also at one order lower.

\paragraph{Local construction.}\label{par:localconstruction}
The book references here and below give background only. We give the local existence and geometric uniqueness arguments for our systems directly.
Here is the existence argument behind these estimates. First work in a uniform spatial chart, including a collar across the inner edge when necessary. For order $s$ extend a function across a flattened edge by $\sum_{j=1}^{s+1}a_j f(-jx)$ in the normal variable $x<0$. Choose $\sum_j a_j(-j)^l=1$ for $0\le l\le s$ by Vandermonde inversion. Matching traces and changing variables give a bounded extension through order $s+1$. Use cutoffs on a smaller collar. For smooth data one can work at each finite order and use uniqueness on the original domain.

Cut off the data outside a smaller chart and continue the coefficients periodically, keeping the symmetrizer positive. For example interpolate the symmetrizer and the symmetrized matrices separately to constant matrices. On the resulting torus write the system as
\[
 \pd_\tau V=A^i(x,\tau,V)\pd_i V+b(x,\tau,V),\qquad S A^i=(S A^i)^t,\quad S>0 .
\]
Take $s>1+\dim X/2$ integral, using the actual spatial dimension for products. Let $J_\delta$ denote convolution with a smooth even approximate identity of radius $\delta$. Replace the principal term by $J_\delta(A^i\pd_i J_\delta V)$. For fixed $\delta$ the right side is locally Lipschitz in $H^s$, so short time integration is a contraction on a ball of continuous paths.

The existence interval is uniform. Indeed $\|\pd_\tau V\|_{H^{s-1}}$ is bounded on that ball independently of $\delta$, controlling $\pd_\tau S$ and keeping values inside the coefficient domain for short time. In the differentiated energy, moving the outer convolution across $S$ costs at most
\[
 C\delta\|\nabla S\|_\infty\|V\|_{H^s}^2\|A\|_\infty\|\nabla J_\delta\|_{L^1},
\]
where the last norm concerns the kernel. This follows by subtracting $S$ at the two convolution points. The last norm is $O(\delta^{-1})$. Integrate the symmetric term by parts. The other commutators at order $l\ge s$ cost in $L^2$ at most
\[
 C_l(\|\nabla A\|_\infty\|V\|_{H^l}+\|A\|_{H^l}\|\nabla V\|_\infty)
\]
by Leibniz and Sobolev interpolation. Thus the order $s$ energy derivative is bounded on the ball. Choose the ball larger than the initial bound times the energy equivalence constant. At each higher order the derivative is bounded by $C_l(1+\|V\|_{H^l}^2)$ on the same interval by smooth composition. Compactness in $H^{s-1}$ and equicontinuity give a subsequence converging there uniformly in time. The limit solves the equation distributionally, with the same bounds by weak compactness. Higher bounds give classical solutions for smooth data.

For two classical solutions integrate the difference energy on shrinking balls. Choose the shrink speed larger than all absolute eigenvalues of $A^i\nu_i$ for unit conormals $\nu$. The boundary term is nonpositive and coefficient differences cost only the difference times bounded first derivatives. Gronwall gives agreement from equal local data. Also $q_i-\pd_iW$ satisfies a homogeneous transport system by the displayed equations for $D$, so the construction solves the wave equation. Uniform charts with a fixed smaller covering radius therefore give a common time and agreeing solutions. At the inner edge use the outflow sign above. At higher orders the linear energy bound continues the solution over the low order interval by restarting before any proposed earlier endpoint. This also permits different extensions at different orders.

At each restart extend the current exterior data anew, before forming $p,q$.
Interpolate the background lapse and spatial metric inside the collar with positive reference values by convex combinations.
Extend the shift smoothly. The extension bounds and the exterior norms control the new existence time.
No estimate on a previous interior continuation enters.
For stationary linear evolution the same argument gives a semigroup by uniqueness, strongly continuous by density of smooth data and the energy bound.

\paragraph{Weights at high order.}
Here are details for passing from a low order bound to arbitrary order.
Write $w$ for the truncated exponential weight and $A_0$ for a principal matrix of the first order system at $V=0$.
Commute spatial derivatives before multiplying by $w$.
Terms from $A_0$ cost $C_k\|wV\|_{H^k}$ since its derivatives are bounded.
Put $a=A-A_0$. Each remaining commutator term is a product of derivatives of $\pd a$ and $\pd V$ of total additional order at most $k-1$.
Place $w$ on the first factor. All derivatives of $w$ divided by $w$ are uniformly bounded.
The product estimate therefore bounds the sum in $L^2$ by
\[
 C_k\big(\|w\pd a\|_\infty\|\pd V\|_{H^{k-1}}
       +\|w\pd a\|_{H^{k-1}}\|\pd V\|_\infty\big).
\]
Here $\pd$ denotes spatial differentiation.
Factor $a$ as $\int_0^1 A_V(x,tV)V\,\dd t$ with time fixed.
The same product estimate and smooth composition bound $\|w\pd a\|_{H^{k-1}}$ by $C_k\|wV\|_{H^k}$ under the low order bound.
This also treats lower terms vanishing at zero. For a coefficient times $F$, put the weight on $F$ instead.
The high coefficient norm then multiplies only the low weighted forcing norm.
These estimates give linear growth in $1+E_k$ on a fixed later interval with bounded low energy.
On the early interval the smallness of $E_k$ gives \eqref{eq:energy} without a constant source.

\paragraph{Limit from the past.}
The order of choices matters. For a forcing bounded by $C_A e^{Av}$, the time integral in \eqref{eq:energy} costs at most
\[
 C_A e^{At}\int_0^{t+j}e^{-(A-C_k)u}\,\dd u
 \le \frac{C_A e^{At}}{A-C_k}\qquad(A>C_k).
\]
At equality the factor $t+j$ prevents a uniform estimate from this bound.
For each large positive integer $j$ take zero Cauchy data for $W_j$ at $-j$. These reduced data need not satisfy the constraints. Fix $k_0\ge6$. Given $A>C_{k_0}$, flatness and \eqref{eq:energy} give
\[
 E_{k_0}(W_j)(t)\le C_A e^{At},\qquad -j\le t\le\tau_0
\]
by integrating the decaying exponential. Choose $\tau_0$ so negative that this improves the smallness bootstrap, proving existence through $\tau_0$ uniformly in $j$. The same solutions then satisfy the estimate for arbitrarily large $A$. For $i>j$, start the difference estimate at $-j$ with norm bounded by $C_A e^{-Aj}$. It gives convergence on compact time intervals at order $k_0-1$ by taking $A$ larger than the difference growth constant.

For every larger $k$ the identical argument gives smallness and all exponential bounds at order $k$ through a possibly earlier $\tau_k$. On $[\tau_k,\tau_0]$ the high order estimates are tame. Explicitly the product inequality
$\|uv\|_{H^k}\le C_k(\|u\|_\infty\|v\|_{H^k}+\|v\|_\infty\|u\|_{H^k})$
and its commutator version used above give a linear bound in $1+E_k$, with constants depending on $k$, the fixed approximate solution on this interval and the already bounded low norm controlling $\pd^2 W_j$ in $L^\infty$. The same inequality after solving for $\pd_\tau^2 W_j$ treats the time commutators. Thus by Gronwall the higher norms are uniformly bounded up to $\tau_0$ for $j$ sufficiently large. Interpolation with the convergent low norm and the equation for time derivatives prove smooth convergence locally in time in every finite weighted order. The limit solves \eqref{eq:reduced} and its difference from $U_a$ is flat.

In particular, in first order variables the extra source for the difference is of the form
$(A(V_i)-A(V_j))\pd V_j$.
At order $k_0-1$ put the weight on the difference and use the uniform order $k_0$ bound on $V_j$.
The product costs at most $C\|w(V_i-V_j)\|_{H^{k_0-1}}$ since $H^{k_0-1}$ is an algebra.
For $i>j$ the initial difference at $-j$ is $O_A(e^{-Aj})$ for every $A$.
Taking $A$ larger than the difference growth constant gives strong convergence on each compact time interval.

\paragraph{Exact constraints.}
The one-form $C(g)$ is now flat and satisfies \eqref{eq:gauge} exactly. Its low order energy at any fixed time is bounded by $C e^{C(t+j)}$ times its energy norm at $-j$ with constants uniform in $j$. The coefficient bounds required here follow from the smooth estimates just obtained. Letting $j$ tend to infinity gives $C(g)=0$. This proves the proposition, including the original Einstein equations and hence all hypersurface constraints.
\end{proof}

\subsection{Invariant departure}

By construction, \eqref{eq:asym} holds before translating time. On any specified exterior annulus fix a radius at which the radial function does not vanish and an angle where the angular factor does not vanish. Such choices exist by ordinary differential equation uniqueness. Varying the azimuth aligns the phase of the leading real mode at each time, since $m\ne0$. Its maximal absolute value there is $c_0 e^{\gamma\tau}$ for $c_0>0$. The error is $o(e^{\gamma\tau})$ in the uniform norm. Choose a sufficiently early fixed terminal time and translate it to zero, absorbing the constant into $u$. This gives a fixed positive lower bound on $|\phi|$. At these small field values $V(\phi)\ge\mu^2\phi^2/4$, and pointwise, putting $Z=g^{-1}(\dd\phi,\dd\phi)$,
\begin{equation}\label{eq:ric}
 \Ric_{\alpha\beta}\Ric^{\alpha\beta}=Z^2+2VZ+4V^2
                =(Z+V)^2+3V^2 .
\end{equation}
This is a positive separation from vacuum even if the derivative is null.

The induced Cauchy fields at $-T$ have size at most $C_k e^{-\gamma T}$ by the smooth formulas for induced data and \eqref{eq:asym}. The lower bound follows already from the scalar $L^2$ norm on the annulus, by integrating the squared real part in azimuth on the background slice. There is no cancellation between the two conjugate harmonics. This proves the waiting time statement. The same reasoning permits $T$ to vary continuously. The ADM assertions at the chosen end follow from the exponential bounds, which include spatial derivatives. These slabs are domains of Cauchy evolution on their interiors. Indeed any past causal curve from an interior point, followed back on the finite slab, cannot cross the inner edge and has bounded spatial speed in a complete reference metric up to that edge. It reaches the initial slice. Local geometric uniqueness therefore identifies the solution with the corresponding part of the Cauchy development \cite{CBG,CB}. This proves the assertions of Theorem~\ref{thm:main} on $X$.

\paragraph{Why the local identification is geometric.}
Here is the argument for all three systems. In each of two smooth solutions with the same data, solve $\Box_g y^\alpha=0$ locally. Give $y^0$ initial value zero and normal derivative one. Give $y^i$ the same spatial coordinates and normal derivative zero. The linear case of the local construction applies after subtracting smooth extensions of these data. The Jacobian is nonsingular initially. In these charts the initial metric is $-({\dd y^0})^2+h$. The second fundamental form fixes $\pd_0 g_{ij}$ since the lapse is initially one and the shift vanishes identically on the slice. The remaining derivatives follow from
\[
 0=g^{ab}(\pd_a g_{b\alpha}-\tfrac12\pd_\alpha g_{ab}).
\]
Indeed the coefficients of the unknown derivatives $\pd_0 g_{00}$ and $\pd_0 g_{0i}$ are respectively $-1/2$ and $-1$ in their own equations, with no mixing.

The scalar data fix both wave data. For Proca the normal equation fixes the normal potential, and the tangential exterior derivative and electric field fix all of $F$. Use the first order symmetric system for $(A,F)$ given below. Its frame derivatives involve only first metric derivatives, which are variables in the wave reduction. In harmonic coordinates the Ricci tensor has principal part $-g^{ab}\pd_a\pd_b g_{\alpha\beta}/2$, by cancellation of derivatives of the contracted Christoffel symbols. Thus the shrinking ball uniqueness estimate applies to the coupled system. The chart identifications agree as germs on overlaps, since an isometry is determined on a normal neighborhood by its value and differential at one point via the exponential map. Both identifications fix the initial slice and preserve its future normal. We need no global maximality assertion. We construct a development containing the observation below.

\section{Completion of the Cauchy data}\label{sec:glue}

We prove the final assertion about complete data. The purpose of the gluing is to remove the artificial inner edge of the initial hypersurface. Nothing in this section is needed to solve the evolution equations on $X$. For background on localized deformation and charge balancing see \cite{CD,CS}. We give details since solving only the gauge-reduced Cauchy problem with unrestricted initial values could give a spurious instability.

\subsection{A reference slice}

Extend the right-hand Kerr slice through the future interior to the other exterior, with its other end a standard Kerr slice at infinity. We record a construction. In the interior use the Boyer--Lindquist graph $t=f(r)$ of the original right-hand slice, with $f'=1-r_*'>0$ near $r_0$. After quotienting out the azimuth the metric on radial graphs, at fixed $\theta$, has radial coefficient
\[
 \Sigma\left(\frac1{\Delta}-\frac{\Delta}{D} f'^2\right),
 \qquad D=(r^2+a^2)^2-a^2\Delta\sin^2\theta .
\]
Thus inside we require $|f'|>\max_\theta\sqrt{D}/|\Delta|$. This holds on the prescribed slice. At a smaller radius $r_b>r_-$ turn the graph smoothly by taking $f=f_b+C\sqrt{r-r_b}$ near the turn, with $C>0$. Interpolate the positive derivatives above the strict lower bound, adjusting $f_b$. Reflect to the other branch with opposite derivative, using the reflection in Killing time and azimuth about the turn, which interchanges the two future horizon branches in the extended Kerr spacetime. Equivalently use $t-r_*$ regular on the other branch with time reversed there. The union is smooth using the signed square root as parameter. It crosses both future horizons away from their intersection. The induced data are smooth and complete. All choices can be made smoothly for nearby $(M',a')$ by keeping a common interior collar and the strict margins fixed, choosing the asymptotic time slices constant on both ends. Identify the slices by $r$ on this collar and the ends, interpolating in regular coordinates. The reference data on the right do not depend on translating $\tau$.

Fix a closed collar with interior $\Omega=(r_a,r_c)\times S^2$ where $r_0<r_a<r_c<r_1$. On its right we want the small exact data from Section~\ref{sec:energy}, and on its left data of nearby Kerr. Use a cutoff with derivative supported strictly inside $\Omega$ to interpolate all data there, retaining agreement on boundary neighborhoods. The scalar and its normal derivative are interpolated as functions, and are now held fixed in the correction.

\subsection{A localized correction with two residual components}

With $h,k,\phi,\pi$ denoting spatial data the constraint map is
\begin{equation}\label{eq:constraints}
 \cF=
 \left(\begin{array}{c}
 R_h+(\tr k)^2-|k|^2-\pi^2-|\dd\phi|_h^2-2V(\phi)\\
 2(\divg_h k-\dd\tr_h k+\pi\,\dd\phi)
 \end{array}\right).
\end{equation}
Take fixed smooth reference pairings and volume on the collar, those of the unperturbed slice. Let $P$ be its derivative in $(h,k)$ at interpolated data and $P_0$ the derivative at the Kerr reference with zero field. Use $P^*u=(A u,B u)$ for the formal adjoint, $u=(N,X')$ a scalar and vector. In this section $X'$ denotes a shift test field.

At the reference the kernel of $P_0^*$ is the two-dimensional space $\cK$ of Kerr Killing data.
We give the local argument in arbitrary spatial dimension greater than one for later use on products. Compare \cite[Section 2]{KID}.
Write $\tau=\tr k$. Variation of $k$ gives
\[
 B_0u=-\cL_{X'}h-2Nk+2(\divg X'+N\tau)h.
\]
Thus $B_0u=0$ gives $\cL_{X'}h=-2Nk$ by tracing.
For the metric variation the lapse and shift contributions to $A_0u$ are respectively
\begin{align*}
 &\nabla^2N-h\Delta N-N\operatorname{Ric}_h-2N\tau k+2Nk^2,\\
 &\cL_{X'}k-(\divg X')k-h\divg(k(X',\cdot)).
\end{align*}
Indeed the vacuum constraints vanish, so varying the volume adds zero to their first variation.
Integrate the momentum term first to get the density
$(-\langle k,\cL_{X'}h\rangle+2\tau\divg X')\,dV_h$ modulo a divergence.
For a variation $H$, use $\delta\divg X'=X'(\tr H)/2$ and integrate $\cL_{X'}H$ by parts.
The scalar multiple of $h$ in the shift contribution is then $-X'\tau-\langle k,\cL_{X'}h\rangle/2$ by the momentum constraint.
When $B_0u=0$, substitution and $R_h=|k|^2-\tau^2$ give
\[
 A_0u=E-h\tr E,\qquad
 E=\nabla^2N+\cL_{X'}k+N(-\operatorname{Ric}_h-\tau k+2k^2).
\]
Here $\tr\cL_{X'}k=X'\tau-2N|k|^2$. Thus the remaining equation is $E=0$.

In Gaussian coordinates $g=-ds^2+h(s)$ put $K=\pd_s h/2$, so $K(0)=-k$.
Solve the vector wave equation $\Box_g Z=0$ locally with $Z=N\pd_s+Y$,
$Y(0)=-X'$, $\pd_s N(0)=0$ and $\pd_sY(0)=\nabla N$.
Then $H=\cL_Z g$ vanishes initially by the first equation and the prescribed derivatives.
The spatial Ricci equation gives $\pd_s K=-\operatorname{Ric}_h-(\tr K)K+2K^2$ in vacuum.
Hence the initial spatial part of $\pd_s H$ is $2(N\pd_s K+\nabla^2 N+\cL_YK)=2E$.
The wave equation gives $\divg_g(H-g\tr_g H/2)=0$ by Ricci flatness. This kills the remaining normal derivatives, with coefficient $-1/2$ for $\pd_s H_{ss}$.
By naturality the Ricci variation on $H$ vanishes. With this divergence condition it is a homogeneous tensor wave equation, so local uniqueness gives $H=0$.
Conversely the Killing equations give these initial identities directly. No division by the lapse occurs.

For Kerr the complex quadratic Weyl invariant is $W=48M^2/(r\pm ia\cos\theta)^6$ up to the dual convention \cite{KerrInv}.
Its real and imaginary parts contract the Weyl tensor with itself and with its dual, respectively. The local Killing flow preserves orientation, so it preserves both. Reversing orientation conjugates $W$.
The absolute Jacobian of its two parts is $36|a\sin\theta||W|^2/(r^2+a^2\cos^2\theta)$.
Off the axis this removes the radial and polar components of $Z$.
The mixed equations in Boyer--Lindquist coordinates give independence of $r,\theta$ since the Killing block has determinant $-\Delta\sin^2\theta\ne0$ there.
The two diagonal equations now read
\[
 g_{tt}\pd_t Z^t+g_{t\ph}\pd_t Z^\ph=0,\qquad
 g_{\ph t}\pd_\ph Z^t+g_{\ph\ph}\pd_\ph Z^\ph=0.
\]
At fixed $r$ each row changes direction with $\theta$ on every open patch, since $a\Delta\ne0$ and $Mar\ne0$.
Thus both coefficients are constant. Continuity across the axis and connectedness give the assertion.

Choose smooth sources $e_i$ supported strictly inside the collar, $i=1,2$, with pairings $\ell_i(u)=\int_\Omega\ang e_i,u\rang$ dual to a basis of $\cK$. One can invert the Gram matrix with a nonnegative interior cutoff. Put $\wgt=e^{-1/d}$ with $d$ smooth positive inside and equal to boundary distance in a small collar of either end. Use the reference covariant derivative $D_0$ and the form
\begin{equation}\label{eq:formglue}
 a_P(u,v)=\int_\Omega\wgt\big(\ang Au,Av\rang+
 \ang Bu,Bv\rang+\ang D_0Bu,D_0Bv\rang\big)
       +\sum_{i=1}^2\ell_i(u)\ell_i(v).
\end{equation}
All integrals without a displayed measure here use reference volume. The extra derivative on the second component gives a fourth-order elliptic system of uniform order on the interior.

\begin{lemma}\label{lem:weight}
For interpolated data sufficiently close to the reference in $C^4$, the form \eqref{eq:formglue} is uniformly coercive on the completion of smooth functions on the closed collar in the norm
$\sum_{j=0}^2\|\wgt^{1/2}D_0^j u\|_2$.
\end{lemma}
\begin{proof}
At the reference there is a pointwise estimate
\[
 |D_0^2u|\le C(|A_0u|+|D_0 B_0u|+|D_0u|+|u|).
\]
Indeed the second derivatives in $A_0$ are $\nabla^2N-h\Delta N$, which determine the Hessian by the trace. The order-one part in $X'$ of $B_0$ is $-\cL_{X'}h+2(\divg X')h$, with trace determining $\divg X'$. Derivatives of the symmetric gradient determine all second derivatives of $X'$ up to curvature times $X'$ by adding the permutations of
$\nabla_i(\nabla_j X'_k+\nabla_k X'_j)$ with signs $+,+,-$ and commuting. Terms involving $N$ in $D_0B_0$ use at most one derivative. The same estimate persists by absorption for nearby data.

For a small fixed $d_0>0$ the weighted $L^2$ norm of the jet $(u,D_0u)$ on $0<d<d_0$ is bounded by its trace norm at $d_0$ times a constant plus $C d_0$ times the weighted norm of its first derivatives there. To check this, integrate along normal segments in parallel frames. For $x<y<d_0$, $\wgt(x)^{1/2}/\wgt(y)^{1/2}\le1$ and the integral operator with kernel $1_{x<y}$ has $L^2$ norm at most $d_0$. The normal volume Jacobians are uniformly comparable. Together with the pointwise estimate this controls the full weighted norm by the form norm and an interior $H^2$ norm, absorbing for small $d_0$.

If the reference estimate failed, a sequence with unit weighted norm and vanishing form would converge along a subsequence weakly in $H^2$ and strongly in $H^1$ on interior compact subcollars. Its limit solves $P_0^*u=0$ and $\ell_i(u)=0$, hence is zero. Regularity follows also from the pointwise Hessian identities, which express the second derivatives of a kernel element in terms of lower jets. The pointwise estimate gives strong interior $H^2$ convergence, contradicting the preceding collar bound. Boundedness of the change in the form by $o(1)$ times the squared weighted norm proves uniform coercivity.
\end{proof}

For a source $f$ solve $a_P(u,v)=\int\ang f,v\rang$ by Lax--Milgram and set
\begin{equation}\label{eq:correction}
 \mathcal R_P f=(\wgt Au,\ \wgt Bu+D_0^*(\wgt D_0Bu)).
\end{equation}
Testing in the interior gives
\begin{equation}\label{eq:right}
 P\mathcal R_P f=f-\sum_i\ell_i(u)e_i .
\end{equation}
We detail the regularity and support properties used in the nonlinear step.

Write $n$ for the spatial dimension and take an integer $j>n/2+3$.
In a finite atlas rescale each ball of radius $s_x=c\min(d(x)^2,1)$ about $x$ to unit size. Choose $c$ small.
Write $\|f\|_{j;p}$ for the supremum of the resulting $H^j$ norms times $\wgt(x)^{-p}$.
On doubled balls the radii remain comparable. The weight ratio $\wgt/\wgt(x)$ and its reciprocal have bounded scaled derivatives of every fixed order since $s_x^m D^m(1/d)=O(1)$ for $m\ge1$.
A uniformly finite cover therefore controls doubled balls too. Local limits agree on overlaps, so these norms give Banach spaces. Put
\[
 Y=\{f:\|f\|_{j;3/4}<\infty\},\qquad
 \|(H,K)\|_Z=\|H\|_{j+2;2/5}+\|K\|_{j+1;2/5}.
\]
Then
\begin{equation}\label{eq:bounded}
 \|\mathcal R_P f\|_Z+\sum_i|\ell_i(u)|\le C\|f\|_Y
\end{equation}
uniformly for bounded sufficiently smooth data near the reference.

Indeed Sobolev embedding gives $\|\wgt^{-1/2}f\|_2\le C\|f\|_Y$. Coercivity bounds the weighted $H^2$ norm and the pairings by the same quantity.
On the doubled scaled ball this gives $\|u\|_{H^2}\le C s_x^{-n/2}\wgt(x)^{-1/2}\|f\|_Y$.
Remove the constant volume scaling and multiply the weak equation \eqref{eq:right} by $s_x^4/\wgt(x)$.
The right side $F$, including the interior sources, has $H^j$ norm at most $C\wgt(x)^{-1/4}\|f\|_Y$.
The scaled form has uniformly bounded coefficients through $j+2$ derivatives. Its second derivative part controls the full Hessian by the algebra in Lemma~\ref{lem:weight}.

Here is the interior estimate. For a coordinate difference quotient $\delta_h$ and an interior cutoff $0\le\chi\le1$, test with $-\delta_{-h}(\chi^4\delta_h u)$.
Discrete integration by parts gives the translated principal form on $\chi^2D^2\delta_h u$. Write $Q$ for the $L^2$ norm of this tensor.
All remaining terms together cost at most
\[
 C(\|u\|_{H^2}+\|F\|_{H^{-1}})(Q+\|u\|_{H^2}).
\]
Indeed coefficient differences cost one bounded derivative. Each differentiated cutoff leaves at least $\chi^2$ after at most two derivatives of $\chi^4$.
On the support and its small translates, $\|\delta_h u\|_{H^1}\le C\|u\|_{H^2}$, so the test has $H^1$ norm at most $C(Q+\|u\|_{H^2})$.
Absorption and weak compactness give one interior derivative.
Repeat on nested balls after $m$ differentiations, $1\le m\le j+1$.
The commutator contains at most $m+1$ derivatives of $u$ inside at most two outer derivatives. Thus the preceding $H^{m+2}$ bound controls it in $H^{-1}$, as required. This proves
\[
 \|u\|_{H^{j+4}(\mathrm{scaled\ ball})}
     \le C s_x^{-C_j}\wgt(x)^{-1/2}\|f\|_Y .
\]
Formula \eqref{eq:correction} costs two ordinary derivatives for $H$ and three for $K$, but restores a factor $\wgt(x)$. Its spare power $\wgt(x)^{1/10}$ absorbs every polynomial loss in $s_x^{-1}$, proving \eqref{eq:bounded}.
For fixed $f$, coercivity bounds the weighted $H^2$ difference by the form difference times the old solution norm.
The extra scaled source is the operator difference applied to the old solution. Its $H^j$ bound gains the coefficient difference through $j+2$ derivatives in the form, with the same exponential and polynomial losses.
Thus the operators depend continuously on data in sufficiently high finite norms.

\subsection{Solving and balancing the constraints}

Let $D_I$ denote the interpolation and $f_I=\cF(D_I)$. This residual has fixed compact support in the open collar. Write
\[
 \cF(D_I+z)=f_I+Pz+\mathcal N_I(z)
\]
with $z$ changing only $(h,k)$. The nonlinear remainder maps a small ball of $Z$ to $Y$ with a quadratic bound and the corresponding Lipschitz bound
\[
 \|\mathcal N_I(z)-\mathcal N_I(z')\|_Y
   \le C(\|z\|_Z+\|z'\|_Z)\|z-z'\|_Z .
\]
In fact \eqref{eq:constraints} uses at most two derivatives of $h$ and one of $k$. Every nonlinear term after Taylor subtraction has at least two correction factors. Their weight is $\wgt^{4/5}$, leaving the positive power $4/5-3/4$ to absorb the polynomial costs of unscaled derivatives. Uniform metric invertibility follows by taking a small ball. Solve by contraction
\[
 f=-f_I-\mathcal N_I(\mathcal R_P f)
\]
in $Y$ for sufficiently small $\|f_I\|_Y$. The corrected data have residual $-\sum_i\ell_i(u)e_i$ by \eqref{eq:right} and depend continuously on the parameters.

We used the algebra property of scaled $H^j$ here. In particular, the inverse metric has a convergent Neumann series for small corrections in that algebra.

To prove smooth extension, write the corrected constraint equation on scaled balls as $aD^4u=b$, with the same normalization as before.
Only second derivatives of the metric and first derivatives of the second fundamental form produce fourth derivatives. They enter linearly, with coefficients depending on the corrected metric but not its derivatives.
Thus the change of principal coefficients uses at most two derivatives of $u$ multiplied by the weight, up to powers of $s_x^{-1}$. It is uniformly small in supremum norm, so strong ellipticity persists.

Suppose the scaled $H^l$ norm of $u$ is bounded by $C_l s_x^{-C_l}\wgt(x)^{-1/2}$, starting at $l=j+4$.
Then $a$ is uniformly bounded in $H^{l-2}$, and $b$ satisfies the same type of bound as $u$ in $H^{l-3}$.
Indeed, after normalization each product with $p\ge1$ correction factors contributes $\wgt(x)^{p/2-1}$ up to polynomial losses. Smooth inversion preserves these estimates by differentiating the inverse matrix identity. The remaining sources $f_I,e_i$ have fixed interior support.
Differentiate $l-3$ times. For each resulting $v=D^{l-3}u\in H^3$, the equation bounds $aD^4v$ in $L^2$ with the same losses. The commutators involve products of $Da$ and $D^4u$ with $l-4$ derivatives distributed between them, controlled by the $H^{l-4}$ product estimate.

Localize $v$ by a cutoff to a small ball, at a cost bounded by $C\|v\|_{H^3}$. For smooth compactly supported $V$ there, Fourier transformation and ellipticity give
\[
 \|D^4 V\|_2\le C\|a(y_0)D^4 V\|_2\le 2C\|aD^4 V\|_2
\]
by absorption at a fixed small scaled radius about $y_0$, since $Da$ is uniformly bounded.
Apply this to mollifications of the localized $v$. Commuting convolution past $a$ on fourth derivatives costs at most $C\|Da\|_\infty\|v\|_{H^3}$.
Indeed integrate one derivative by parts. When it hits the kernel, the factor $|a(y)-a(z)|\le C|y-z|$ keeps its integral norm bounded.
Weak compactness and a finite interior cover now give the scaled $H^{l+1}$ estimate.

By induction and Sobolev embedding each ordinary derivative of the correction decays like $\wgt^{1/2}$ times a polynomial in $s_x^{-1}$. Thus extension by zero is smooth.
For smooth convergence of the interpolation to the reference, the bounds tend to zero at each fixed order after the same losses. Each source either tends to zero on a fixed compact set or contains a factor small by the preceding estimate.

It remains to make the two residual components vanish. Pair the corrected residual with the two reference Killing data. This detects its two coefficients exactly. Let $p=(\delta M,\delta J)$ vary the mass and angular momentum of the Kerr data on the left, and let $\delta$ measure the small right data change on the collar in a sufficiently high fixed norm. The resulting map to $\R^2$ has the form
\begin{equation}\label{eq:balance}
 Bp+O(\delta)+O((|p|+\delta)^2).
\end{equation}
Indeed the correction is $O(|p|+\delta)$, and its linear contribution pairs to zero by integration by parts against $\ker P_0^*$ since it vanishes to all orders at the edges. The same argument removes any interpolation dependence in the first variation for $p$.

For completeness $B$ is invertible by the constraint boundary flux. Integrate the linearized constraints paired with a reference Killing datum. The interior term after integration by parts vanishes, leaving the boundary expression. For the cutoff Kerr variation it is zero on the right and on the left equals, up to orientation, the flux of the full Kerr variation. The latter is divergence free in this integrated sense, since the full variation solves the linearized constraints. It can be evaluated on a large sphere of the \emph{right} reference end by integrating over the region between the left collar edge and that sphere. For the stationary Killing field the limit is $16\pi\,\delta M$ up to sign. Indeed the principal scalar curvature boundary term there is
\[
 \int_{S_R}(\pd_j\dot h_{ij}-\pd_i\dot h_{jj})\,\nu^i\,\dd A
\]
in Cartesian coordinates. Lapse error $O(r^{-1})$, lapse derivative $O(r^{-2})$, and decaying stationary shift give vanishing corrections by $\dot h=O(r^{-1})$, $\pd\dot h=O(r^{-2})$, $k,\dot k=O(r^{-3})$ on the constant $t$ Kerr end. For the axial field the lapse is zero and the shift is the axial generator up to sign. The boundary term is the variation of $2\int_{S_R}(k-(\tr k)h)(\nu,\Phi)\,\dd A$ up to that sign. This follows also by differentiating the integrated momentum equation, since the volume term linear in $\cL_\Phi\dot h$ integrates to zero on an invariant shell. Terms from metric variations in this boundary expression are $O(r^{-1})$ after integration. Its limit is $\pm16\pi\,\delta J$. These are the usual Kerr ADM charges, and $(M,a)\mapsto(M,Ma)$ has nonsingular derivative. This verifies \eqref{eq:balance} with nonsingular $B$.

To compute both constants directly, put $n_i=x_i/r$ in the Cartesian coordinates associated with the Boyer--Lindquist sphere.
The Kerr spatial metric has $h_{rr}=1+2M/r+O(r^{-2})$ and angular block $r^2 g_{\mathbb S^2}+O(1)$.
Hence $\dot h_{ij}=2\delta M n_i n_j/r+O(r^{-2})$.
Using $\pd_j n_i=(\delta_{ij}-n_i n_j)/r$ gives
\[
 (\pd_j\dot h_{ij}-\pd_i\dot h_{jj})n_i=4\delta M/r^2+O(r^{-3}).
\]
For rotation the stationary shift has only the component $B^\ph=g_{t\ph}/g_{\ph\ph}=-2J/r^3+O(r^{-4})$.
With lapse $N=1+O(r^{-1})$, stationarity gives, up to the convention for $k$,
\[
 k_{r\ph}=\frac{h_{\ph\ph}}{2N}\pd_r B^\ph
 =3J\sin^2\theta/r^2+O(r^{-3}).
\]
The trace term vanishes because $\Phi$ is tangent to the sphere.
Thus the mass integral gives $4\cdot4\pi\,\delta M$, and the axial integral gives $2\cdot3\cdot(8\pi/3)\,\delta J$ up to sign.
Here $8\pi/3$ is the integral of $\sin^2\theta$ over the unit sphere.
Varying mass alone gives only one direction.

Write the continuous paired residual as $Bp+R(p)$.
For $\delta>0$, choose $C$ large and then $\delta$ small.
By \eqref{eq:balance}, $p\mapsto-B^{-1}R(p)$ maps the closed ball $|p|\le C\delta$ into itself.
Brouwer's fixed point theorem gives a zero of the residual. If $\delta=0$ take $p=0$.
The correction yields smooth exact data tending to the reference in every finite order. They are complete, with the indicated two asymptotic ends.

\subsection{A development containing the observation}

We need only a short evolution of the complete slice. Translate time so that the initial slice is $s=0$ and the observation occurs at $s=T$. Choose the observation strictly before the end of the constructed solution, leaving a margin $\epsilon>0$.
Fix $r_c<b<r_1$. On the right of $b$ keep the initial lapse, shift and reference connection of the constructed solution.
Extend these smoothly to the other end, using a positive lapse, zero shift and a product connection there. Connections admit affine interpolation.

The second fundamental form fixes the time derivative of the spatial metric. The wave gauge fixes the other time derivatives uniquely.
Indeed a difference $\dd s\otimes H$ of first jets, with $H$ zero on spatial pairs, changes the lowered gauge covector by
\[
 H((\dd s)^\sharp,\cdot)-\tfrac12\dd s\,\tr_g H.
\]
In a frame with unit normal $n$, the spatial components determine $H(n,i)$ and the normal component determines $H(n,n)$ since $\dd s(n)>0$.
Thus the full initial jets agree on the right.

Solve the reduced equations on a strip $|s|<a<T$ about the complete slice. The local argument of Section~\ref{sec:energy} applies in both time directions. The compact middle and the asymptotic charts give uniform local Sobolev bounds and uniform hyperbolicity.
Initially the gauge covector vanishes. Its tangential derivatives therefore vanish as well. In an orthonormal frame the normal row of its trace-reversed symmetrized gradient equals half its normal derivative there.
The constraints set this row to zero. Stress conservation and the contracted Bianchi identity give the homogeneous gauge wave, so the gauge remains zero. For the Proca application below, first propagate the matter constraints by their transport equations.

On $b<r<b+\rho$ every future causal direction satisfies $dr/ds\le-\kappa$ for some $\rho,\kappa>0$. This follows from the strict interior Kerr cone inequality and smallness, decreasing $a$ for the strip solution.
Compare the two reduced solutions on $0<s<a$, $b<r<R-Cs$, with $C$ larger than their radial speeds.
After first order reduction, coefficient differences multiply smooth derivatives of the second solution. Both boundary fluxes are outgoing. The energy inequality and zero initial difference give equality by Gronwall. Let $R$ tend to infinity.

Thus the fields agree on the overlap in the open set
\[
 ((-a,a)\times\Sigma)\ \cup\ ((0,T+\epsilon)\times\{r>b\}),
\]
where $\Sigma$ denotes the complete slice. To check the Cauchy property, follow a past causal curve from $(s_*,r_*)$ above the strip.
Until it enters the strip its radius stays at least $\min(r_*,b+\rho/2)>b$ by the cone inequality. In particular it cannot end at the missing corner $(a,b)$.
Spatial speed is bounded in a complete auxiliary metric on each closed time interval under consideration. Hence a finite lower time endpoint gives a spatial limit, and the curve continues if that limit lies in the domain.
This forces entry into the strip and continuation to zero for every past inextendible curve from positive time. The same argument forward from negative time gives existence of a crossing. Strict temporality gives uniqueness.
This proves the remaining assertion of Theorem~\ref{thm:main}. \hfill$\square$

\section{An instability in the vacuum Einstein equations}\label{sec:vacuum}

We next consider vacuum gravity on a spacetime with a compact spatial factor. A linear superradiant mechanism for rotating black branes has been proposed and studied in \cite{CY,IPGC}. In particular \cite{IPGC} predicts instability even for very small compact directions, deriving equations for tensor and vector perturbations. Here we give an exact nonlinear result. Two additional issues are that the compact momenta need not match any mass obtained by bifurcation, and that at nonlinear orders \emph{the gauge equation itself} can have unstable modes.

Write $\mathbb T^p=\R^p/\Lambda$ for a flat torus with its Euclidean metric $g_F$, where $\Lambda$ is any full lattice. Let $\mathcal R$ be the Riemann tensor as an endomorphism of two-forms,
$(\mathcal R U)_{ab}=\tfrac12 R_{ab}{}^{cd}U_{cd}$, with the convention that the trace is half the scalar curvature. Define the curvature scalar
\[
 \mathcal I(g)=[z^7]\det(1+z\mathcal R).
\]
It vanishes identically on every product of a four-dimensional metric with a flat factor.

\begin{theorem}[Vacuum black branes]\label{thm:vacuum}
For every $p\ge2$, every flat $\mathbb T^p$ and every $0<|a|<M$, the vacuum metric $g_0=\gk+g_F$ is nonlinearly unstable. More precisely, on $(-\infty,0]\times X\times\mathbb T^p$ there exist smooth Ricci-flat metrics with
\[
 \|g-g_0-h_1\|_{k,\eta}=O_k(e^{3\gamma\tau/2}),\qquad
 \sup_{\{R_1<r<R_2,\,\tau=0\}}|\mathcal I(g)|\ge c>0 ,
\]
for every fixed $k$ and any prescribed exterior annulus, with the same slicing and norms extended by the flat factor. Here $h_1$ is a nonzero growing linearized vacuum mode, real and of order $e^{\gamma\tau}$. Its torus dependence can be chosen as the cosine of \emph{any} nonzero reciprocal lattice frequency. The frequencies in Theorem~\ref{thm:linear} work with $\mu$ equal to the length of this frequency.

In particular arbitrarily small smooth vacuum data with the same asymptotic charges at the designated end undergo a fixed invariant departure. They may be completed on a two-ended hypersurface with ends asymptotic to Kerr times the torus, retaining the slab for $r\ge r_1$ as in Theorem~\ref{thm:main}.
\end{theorem}

\begin{proof}
\textbf{The polarization.}
Take $0\ne\xi\in\R^{p*}$ with $\xi(\Lambda)\subset 2\pi\Z$ and put $\mu=|\xi|$. Use parallel orthonormal covectors $\dd y=\xi/\mu$ and $\dd z$ perpendicular to it in the flat factor. Only the differentials and the function $\cos(\mu y)$ need be globally defined. Let
\[
 g_5=\gk+\dd y^2,\qquad
 u=\phi_{\rm lin}\cos(\mu y),\qquad
 h_1=u\left(2\dd z^2-\tfrac23 g_5\right).
\]
The field $u$ here is just a coefficient of the metric. It obeys $\Box_{g_0}u=0$. The tensor in parentheses is parallel and its contraction with the curvature in the linearized Ricci wave operator vanishes by Ricci flatness of each factor. Moreover $\tr_{g_0} h_1=-4u/3$. Thus the trace reversal $h_1-\tfrac12(\tr h_1)g_0$ has only flat components orthogonal to $\dd y$ and its divergence vanishes. This checks both the linearized vacuum equation and the linearized gauge. The use of a trace in the five-dimensional block is what permits this polarization already at $p=2$.

\paragraph{Inverses for nonzero harmonics.}
Use the same gauge with reference $g_0$. On the product, twice the first variation of reduced Ricci and the one-form gauge wave split in parallel flat frames by the number of flat indices. At torus frequency $\zeta$, the blocks of the former are respectively the four-dimensional reduced tensor, one-form and scalar operators with the addition of $|\zeta|^2$ in the $-\Box$ convention. The latter has one-form and scalar blocks with the same addition. Indeed on a Ricci-flat background the reduced linearization is the rough wave with curvature action $-2R_{acbd}h^{cd}$ in this convention, by commuting the derivatives of the linearized connection. The curvature is entirely four-dimensional. On the zero harmonic all these massless blocks have \eqref{eq:AHW}. Lemma~\ref{lem:metric} applies to the scalar and one-form blocks too, by the identical calculation of \eqref{eq:transport}.

For $\zeta\ne0$ all the blocks have meromorphic inverses on $\Rea s>0$ on the graph spaces of Lemma~\ref{lem:massive}, mapping $\cS$ to $\cS$ away from poles with the same regularity of Laurent coefficients. Here is the verification for systems. Use a fixed positive bundle metric which is Euclidean in the Cartesian component frame on the end. At infinity the model is the scalar drift operator of that lemma times the identity. The remaining matrix coefficients are $O_b(1/r)$, so the integrated form error has the same bound componentwise. The massless inverse on the near part is the corresponding block of \eqref{eq:AHW}, and the order and support of the commutators are unchanged. At a large positive real parameter the time-domain estimate uses the sum of component energies, with bounded lower terms, and exterior Dirichlet uniqueness in $\tau$ follows by the same coercive estimate. Regularity by the near inverse, exterior ellipticity and polynomial weights uses only these properties. This proves the assertion, without assuming any massive mode stability.

\paragraph{The constraint at a pole.}
Seek a formal metric with the displayed first coefficient, with finite torus Fourier sums at each order. Require $\cA_1$ for the zero harmonic and $\cS$ for the others in $t_*$ time. At the next order the reduced Ricci source has classes $\cA_2$ and $\cS$ respectively, since any nonzero harmonic has at least one nonzero input harmonic. Assume all preceding orders satisfy both equations, vacuum Ricci and gauge. Denote the new linear equation by
\[
 \mathcal L_0 h_n=F_n .
\]
The trace reversal of $F_n$ need not be divergence free. To keep track of this distinction, set $h_n=0$ in the truncated series and let $R$ and $c$ be the coefficients of order $n$ of Ricci and gauge of the truncation. With $\delta^* c=\nabla_{(a}c_{b)}$ on $g_0$ the equations are
\begin{equation}\label{eq:nonzero}
 D\Ric\,h_n=-R,\qquad DC\,h_n=-c,\qquad
 F_n=-2R+2\delta^*c .
\end{equation}
The contracted Bianchi identity for the truncated metric shows that the trace reversal of $-2R$ has zero background divergence, since all lower Ricci coefficients vanish. The trace reversal of $F_n$ has in addition the divergence of the trace reversal of $2\delta^*c$. We next arrange the prescribed gauge \emph{and} the Ricci equation simultaneously.

On the zero harmonic solve the reduced equation by the massless inverses. Its gauge coefficient $DC\,h_n+c$ then solves the homogeneous massless one-form wave by the contracted Bianchi identity, and is zero by \eqref{eq:AHW}. For a nonzero harmonic $\zeta$ work separately at each exponential $e^{s t_*}$. Represent any source $e^{st_*}\sum_j t_*^j f_j$ by the principal part
\[
 \mathfrak f(w)=\sum_j\frac{j! f_j}{(w-s)^{j+1}},
 \qquad
 \operatorname*{Res}_{w=s} e^{w t_*}\mathfrak f(w)
       = e^{s t_*}\sum_j t_*^j f_j .
\]
The flat harmonic is understood. Differentiation of a represented field corresponds to the transformed differential operator on its representative, modulo holomorphic terms. This follows by taking the residue after differentiation.

Apply this representation to the trace reversal of $-2R$. Its divergence is holomorphic by Bianchi, since a zero exponential polynomial means every coefficient of the principal part vanishes. Complete the representative to an \emph{exactly} divergence-free meromorphic tensor as follows. Write $Y$ for the unit flat direction of $\zeta$, and $a,b$ for all perpendicular indices including the four Kerr indices. Keep the perpendicular block $S_{ab}(w)$, then prescribe
\[
 S_{Yb}(w)=-\frac{\widehat\nabla^{a}(w) S_{ab}(w)}{i|\zeta|},
 \qquad
 S_{YY}(w)=-\frac{\widehat\nabla^{a}(w) S_{aY}(w)}{i|\zeta|}.
\]
Here the hat includes the usual time substitution and flat derivatives on that harmonic. The product connection is split, so these formulas impose zero divergence. The first replacement changes only a holomorphic term, and hence so does the second. All coefficients are rapidly decreasing. Invert trace reversal by $S\mapsto S-g_0\tr S/(D-2)$ with $D=4+p$ to obtain a representative $\mathfrak r$ of $-2R$. Use the original representative $\mathfrak c$ of $c$.

On a sufficiently small punctured disk solve
\[
 \widehat{\mathcal L}_0(w) H(w)=
       \mathfrak r(w)+2\widehat{\delta^*}(w)\mathfrak c(w)
\]
by the meromorphic inverse. To see why the gauge holds even at a common pole, let $B=\divg G=DC$, with $G$ trace reversal. On the Ricci-flat product,
\[
 B(2D\operatorname{Ric})=0,\qquad B(2\delta^*)=\Box_1,\qquad
 B\mathcal L_0=-\Box_1 B.
\]
The first identity differentiates contracted Bianchi. In the second, trace reversal cancels the gradient of the divergence and the commutator contracts Ricci. The third follows by subtraction.
All three identities hold at the running parameter $w$. Applying $\widehat B(w)$ and using $\widehat B(w)\mathfrak r(w)=0$ gives
\[
 \widehat\Box_1(w)\big(\widehat B(w)H(w)+\mathfrak c(w)\big)=0.
\]
Shrink the disk so its punctured part has no pole of either inverse. The one-form in parentheses is smooth and rapidly decreasing, hence in the graph domain. It therefore vanishes throughout the punctured disk.
Substitution gives $2\widehat{D\operatorname{Ric}}(w)H(w)=\mathfrak r(w)$ there.
Taking the residue after multiplication by $e^{w t_*}$ gives both equations in \eqref{eq:nonzero}.
Only now can we discard holomorphic terms. Before inversion even a constant source can contribute a residue when multiplied by $(w-s)^{-1}$.
Take real parts and average under inversion of the torus to preserve reality and the symmetry of $h_1$. The induction is complete.

\paragraph{Exact metric and invariant.}
The cutoff summation and Proposition~\ref{prop:flat} apply with the product spatial norms. At each order there are finitely many Fourier modes, and no uniform estimate in the torus frequency is required. In the energy proof take $k_0>(3+p)/2+4$, using spatial derivatives also in the compact variables. The inner edge is still spacelike with the same orientation. All product estimates, extension arguments, and gauge propagation go through with these dimensions. The correction retains inversion symmetry by uniqueness of the forward problems. This proves the exact vacuum equation and the asymptotic estimate.

For the curvature test the Kerr block $B$ of $\mathcal R(g_0)$ on four-dimensional two-forms has nonzero determinant. Indeed the usual type D curvature formula in a principal null frame gives on self-dual two-forms eigenvalues proportional to $(-2,1,1)M/(r-ia\cos\theta)^3$, with the conjugate block on anti-self-dual forms \cite{Chandra}. Alternatively, nonvanishing at a point of any prescribed open annulus suffices. This follows by analyticity from the leading Schwarzschild tidal matrix at infinity, which has these eigenvalue ratios and nonzero determinant on both blocks.

All other components of the background operator vanish. Differentiating the sum of principal minors of order seven therefore gives $\det B$ times the trace of the varied operator on the complementary two-forms. This complement consists of mixed and purely flat two-forms. Write $b_1,b_2$ for the corresponding partial traces of the variation. Tracing the linearized vacuum equation in the flat directions gives $b_1+2b_2=0$, by counting the flat indices. Variation of the contractions contributes nothing to these traces since the background curvature has no flat slot. The only contributing pure flat plane is the $y,z$ plane. Its linearized sectional curvature is $-\tfrac12\pd_y^2(2u)=\mu^2u$. Consequently
\[
 D\mathcal I_{g_0}h_1=-\mu^2\,(\det B)\,u .
\]
Choose the angle and flat phase and translate time as in the four-dimensional argument. The error on a compact annulus is $O(e^{3\gamma\tau/2})$, proving the fixed separation. This is a scalar test on the full spacetime, requiring no choice of product decomposition for the perturbed solution.

\paragraph{Complete vacuum data.}
Use the product collar in Section~\ref{sec:glue} and restrict to tensors invariant under $x_F\mapsto-x_F$.
The local wave extension there gives a Killing field over a smaller Kerr neighborhood times the whole torus, by compactness and uniqueness.
At each Kerr point the flat components solve the torus Killing equation. Its trace gives zero divergence, so its divergence gives the flat Laplace equation.
Thus the flat components are constant on the torus. Integrate the mixed Killing equations
$\pd_\alpha Z_A+\pd_A Z_\alpha=0$ over the torus, where $A$ indexes the flat directions and $\alpha$ the Kerr directions.
Periodicity gives $\pd_\alpha Z_A=0$, and substitution gives $\pd_A Z_\alpha=0$.
The field therefore splits into a Kerr Killing field and a translation. Inversion reverses every translation, leaving exactly the two Kerr generators.

The trace inversions in the adjoint estimate now divide by spatial dimension minus one, still nonzero. The rescaled $L^2$ factor becomes $s_x^{-(3+p)/2}$, still a polynomial loss. Use invariant $e_i$, weights and interpolation. Testing the variational equation against invariant tests suffices for the full equation by averaging arbitrary tests, and the fixed point preserves the symmetry. The balancing matrix is the previous one times the volume of the flat factor, since all reference parameter variations are products. This proves completion, with the same outflow argument. The asymptotic charges are unchanged at the right end by exponential decay.
\end{proof}

\section{The missing polarization for a single circle}\label{sec:string}

The polarization in Section~\ref{sec:vacuum} requires two independent flat directions. A circle forces us to confront the massive spin-two system on Kerr itself. We give the argument in three steps, separation, the spectrum of one branch, and an invariant for the resulting vacuum evolution.

For positive rotation the small-circle bound of Cardoso and Lemos \cite{CLcircle} uses the lowest positive azimuthal number $m=1$ in their scalar estimate. For any circle length $L_c$, taking $m$ larger gives $m\Omega_H>2\pi/L_c$. Thus this sign condition imposes no lower bound on $L_c$. We do not extrapolate their small-mass approximation.

\begin{theorem}[Massive spin two and vacuum black strings]\label{thm:string}
For every $0<|a|<M$, every $\mu>0$ and every fixed integer $m$ with $m\oh>\mu$, the system
\begin{equation}\label{eq:FP}
 \Box_{\gk}h_{ij}+2R_{ikjl}h^{kl}=\mu^2 h_{ij},\qquad
 \nabla^i h_{ij}=0,\qquad h^i{}_i=0
\end{equation}
has infinitely many nonzero ingoing, exponentially bound, growing modes of azimuth $m$. For the branch constructed below,
\[
 \omega^2-\mu^2=-\alpha^2 L^{-2}+5\alpha^2 L^{-3}+o(L^{-3}),
 \quad \Ima\omega>0,\qquad
 \frac{\log(M\Ima\omega)}{\ell\log\ell}\longrightarrow -4 .
\]
Consequently the nonlinear vacuum conclusion of Theorem~\ref{thm:vacuum} holds also for $p=1$, at every circle length, using the frequencies here and the curvature invariant $[z^8]\det(1+z\mathcal R)$.
\end{theorem}

\subsection{A direct verification of the separated ansatz}

For earlier numerical results see \cite{DLPS}, and for a different separation see Dias and Santos \cite{DS}. The scalar and vector ansatz and the spectral curve are due to Gray, Skoup\'y and Witzany \cite{GSW}. We give a self-contained verification of sufficiency on Kerr. In particular no symmetry-operator eigenvalue or completeness assertion from that preprint is needed. The useful simplification below is that taking a divergence after twisting \emph{both} indices gives the ordinary divergence constraint without solving a coupled system.

Use Carter coordinates $y=a\cos\theta$, $\chi=\ph/a$, $u=t-a\ph$ in this subsection. Put $D_r=\Delta$, $D_y=a^2-y^2$, $\Sigma=r^2+y^2$. The two Killing squares in the metric are
$-D_r(\dd u+y^2\dd\chi)^2/\Sigma+D_y(\dd u-r^2\dd\chi)^2/\Sigma$.
The principal two-form $k$ and primary Killing field $\xi$ obey
\[
 k=\dd[-\tfrac12((r^2-y^2)\dd u+r^2y^2\dd\chi)],\qquad
 \xi=\pd_u,\qquad
 \nabla_l k_{ij}=g_{li}\xi_j-g_{lj}\xi_i .
\]
Here $g=\gk$. We verify the differential identity for this closed conformal Killing--Yano tensor \cite{FKK} and deduce the curvature commutation from it.
Write $U=\dd u+y^2\dd\chi$, $V=\dd u-r^2\dd\chi$, $R=D_r/\Sigma$, $Y=D_y/\Sigma$.
The base and Killing blocks are $h=\dd r^2/R+\dd y^2/Y$ and $G=-RU^2+YV^2$.
The mixed rows $B_a=k_{a\cdot}$ are $B_r=-rU$, $B_y=yV$, and $w=\xi^\flat=-RU+YV$.
The ingoing change adds only a radial multiple of $\dd r$ to $U$ and leaves $V$ unchanged.
At the axis $U$ contains $\sin^2\theta\,\dd\ph$, and $\dd y\wedge V$ contains the smooth sphere area form. Thus $k$ extends across both coordinate singularities.

Use capital indices for the Killing coordinates. The mixed connection coefficients are
\[
 \Gamma^I_{aJ}=\tfrac12(G^{-1}G_{,a})^I{}_J,\qquad
 \Gamma^a_{IJ}=-\tfrac12 h^{ab}G_{IJ,b}.
\]
Since $U_y=2y(U-V)/\Sigma$ and $V_r=-2r(U-V)/\Sigma$, the coordinate derivatives in the moving coframe $(U,V)$ are
\[
 G_{,r}=\begin{pmatrix}-R_r&-2rY/\Sigma\\-2rY/\Sigma&2rY/\Sigma\end{pmatrix},\quad
 G_{,y}=\begin{pmatrix}-2yR/\Sigma&2yR/\Sigma\\2yR/\Sigma&Y_y\end{pmatrix}.
\]
Using $\Gamma^r_{rr}=-R_r/(2R)$, $\Gamma^y_{rr}=-yY/(R\Sigma)$, $\Gamma^r_{ry}=y/\Sigma$ and their interchanges gives
\[
 \big(\pd_a B_b-\Gamma^d_{ab}(h)B_d-\tfrac12 B_b G^{-1}G_{,a}\big)_{ab}
 =\begin{pmatrix}-U+YV/R&0\\0&V-RU/Y\end{pmatrix}=h\,w.
\]
Closure now gives $\nabla_I k_{ab}=0$. For three Killing slots the row with first index $I$ is
\[
 \tfrac12\sum_a h^{aa}G_{I\cdot,a}\wedge B_a
 =RY(V_I-U_I)U\wedge V=G_{I\cdot}\wedge w.
\]
Simultaneous reversal of the Killing coordinates preserves $g$ and negates $k$, so components of $\nabla k$ with evenly many Killing slots vanish.

Return to spacetime indices. Write $F_{ab}=\nabla_a w_b=-F_{ba}$ and use $[\nabla_a,\nabla_b]v_c=R_{abcd}v^d$. The identity just proved gives
\begin{align*}
 -k_c{}^eR_{abed}-k_d{}^eR_{abce}&=[\nabla_a,\nabla_b]k_{cd}\\
 &=g_{bc}F_{ad}-g_{bd}F_{ac}-g_{ac}F_{bd}+g_{ad}F_{bc}.
\end{align*}
The last line changes sign upon exchanging pairs. Adding the exchanged equation shows that the four actions of $k$ on the curvature slots sum to zero.
Since this skew action preserves the metric, it commutes with contraction. Thus $Jh=k_{(i}{}^a h_{j)a}$ commutes with $h\mapsto R_{iajb}h^{ab}$.
Contracting $a,c$ instead and using Ricci flatness and the cyclic identity gives
\[
 -2F_{bd}=k^{ae}R_{abde}=-\tfrac12 k^{ae}R_{aebd}.
\]

Label the four vectors in coordinates $(u,r,y,\chi)$ by $x=r,-r,-iy,iy$, respectively,
\[
 e_{\pm r}=(r^2/D_r,\ \pm1,\ 0,\ 1/D_r),\qquad
 e_{\mp iy}=(-y^2/D_y,\ 0,\ \pm i,\ 1/D_y).
\]
Thus $e_x^i k_i{}^j=x e_x^j$, $\xi_x=\xi\cdot e_x=-1$, $e_x x=1$.
The only metric pairings are between $x,-x$, with inverse entry
$g_x=-\Delta_x/(2\Sigma_x)$ where $\Sigma_x=x^2-z^2$ for either member $z$ of the other pair. Write $\Delta_x=a^2+x^2-2M_x x$ with $M_r=M,\ M_{-r}=-M,\ M_{\pm iy}=0$. A signed index denotes an actual member of this four-element set, with no implicit summation. Use the modal factor $e^{\sigma u+iq\chi}$, where
\[
 \sigma=-i\omega,\quad q=am-a^2\omega,\quad
 \rho(x)=\sigma x^2+iq,\qquad D_\pm=\pm\pd_x+\rho(x)/\Delta_x .
\]
On mode components $e_x,e_{-x}$ act as $D_+,D_-$ when $x$ is the current variable.
At $y=0$ keep the two angular labels distinct. The frame identities there follow by continuity from $y\ne0$.

Let $c$ be a nonzero complex parameter and set
\[
 p_\pm=1\pm cx,\quad d_\pm=p_\pm^2+\epsilon,\quad
 K_0=\frac{2\mu^2-4c\sigma}{c^2},\qquad
 \lambda_* =2+\frac{6\sigma}{c}+\frac{(3\epsilon-1)\mu^2}{c^2}.
\]
The scalar curve we use is
\begin{equation}\label{eq:curve}
 4c^2a^2-4ciq(2+\epsilon)-2(1+\epsilon)\lambda_*
                   -K_0(1+\epsilon)^2=0 .
\end{equation}
Assume for now that $d_\pm$ and all sums $2+c(x+z)$ of two polarization factors are nonzero, allowing repetitions. On the separated scalar $Z=e^{\sigma u+iq\chi}R(r)S(y)$ define
\[
 V_{\pm x}=\frac{p_\pm D_\pm Z-cZ}{d_\pm}.
\]
As usual when $D_\pm$ act on $Z$ the common mode factor is left out of differentiation except for the displayed $\rho$ term. Impose for both variables $x=r,-iy$ the scalar equation
\begin{equation}\label{eq:scalarspin}
 (\Delta_x Z')'-\frac{\rho^2}{\Delta_x} Z
       -2c\Delta_x(V_x+V_{-x})-(\mu^2x^2+\lambda_*)Z=0 .
\end{equation}
It also holds in the signed opposite variable by substitution. With $P=1+ck$ acting on covectors and $L V=\nabla_i V_j+\nabla_j V_i$, construct $h$ by
\begin{equation}\label{eq:twist}
 (P^2+\epsilon)V=P\dd Z+cZ\xi^\flat,\qquad (1+cJ)h= L V .
\end{equation}
The first is exactly the component formula for $V$, and the second is invertible under the stated conditions.

\paragraph{Two scalar identities.}
Set $W_\pm=\Delta_x V_{\pm x}$, $A=\mu^2 x^2+\lambda_*$, and $H=c\Delta_x'-2c\rho-p_+(A+\rho')$. Product differentiation in \eqref{eq:scalarspin} gives
\begin{equation}\label{eq:sep1}
 d_+ D_- W_+=H Z-2cp_+ W_-,\qquad
 D_- W_++D_+ W_-=K_0 Z .
\end{equation}
For the first equality use
\[
 D_-(\Delta_x D_+Z)=-(A+\rho')Z-2c(W_++W_-).
\]
Differentiating $1/d_+$ contributes $2cp_+W_+$ after multiplication by $d_+$.
This cancels the $W_+$ term. Differentiating $p_+$ and applying $D_-$ to $-c\Delta_x Z$ gives
$c\Delta_x' Z-c\Delta_x(D_++D_-)Z=(c\Delta_x'-2c\rho)Z$.

For the second equality add the first and its opposite-index version after dividing by $d_\pm$. Multiplying the difference from $K_0Z$ by $d_+d_-$ leaves $Z$ times
\[
 4c^2(a^2-x^2)-4c(2+\epsilon)\rho
 -2(1-c^2x^2+\epsilon)A+4c\sigma x^2(1-c^2x^2-\epsilon)-K_0 d_+ d_- .
\]
The fourth and second degree coefficients vanish by $K_0,\lambda_*$, the constant by \eqref{eq:curve}.
Since the metric volume density is $\Sigma$, taking the difference of the pair equations gives
\begin{equation}\label{eq:scalarid}
 \divg V=0,\qquad \Box Z=\mu^2 Z+4c\,t_0,\qquad t_0=\xi^i V_i .
\end{equation}
Indeed $2\Sigma\divg V$ is minus the radial sum in \eqref{eq:sep1} plus the angular sum, and $2\Sigma t_0$ is the radial $W_++W_-$ minus its angular counterpart. The wave formula follows in the same way from \eqref{eq:scalarspin}. Taking the trace of \eqref{eq:twist} gives $\tr h=0$.

\paragraph{A double twist.}
Write $P P h$ for $P$ acting on both indices, and put
\[
 t_1=\xi^i(kV)_i,\qquad l=k^{ij}\nabla_i V_j,\quad
 W=2PV-\dd Z,\qquad F=2c^2 t_1-2c\sigma Z .
\]
We will use the identities
\begin{equation}\label{eq:double}
 P P h-\epsilon h=L W+F g,\qquad
 2c(t_0+l)=2\mu^2 Z-F,\qquad
 \divg W=\mu^2 Z-F .
\end{equation}
To prove the first, expand derivatives of $k$ in
\[
 \begin{aligned}
 PP LV&=2(1+cJ)L(PV)-L(P^2V)+2c^2t_1g,\\
 (1+cJ)L(\dd Z)&=L(P\dd Z+cZ\xi^\flat)-2c\sigma Zg .
 \end{aligned}
\]
For example the differentiated-$k$ terms of $L(kV)$ are $2gt_0-\xi^\flat\otimes V-V\otimes\xi^\flat$. Those of $L(k^2V)$ are $2gt_1$ minus the symmetrized sums of $\xi^\flat$ with $kV$ and of $k\xi^\flat$ with $V$. Substitution gives the displayed identities. Apply $1+cJ$ to the proposed first equality of \eqref{eq:double}, use \eqref{eq:twist} and cancel. For the second equality take the divergence of the first equation of \eqref{eq:twist}. We have
\[
 \divg(kV)=3t_0+l,\qquad
 \divg(k^2 V)=-K_0 Z/2+2t_1 .
\]
For the latter identity the pair sum becomes
\[
 D_-(x^2W_+)+D_+(x^2W_-)=x^2K_0Z-2x(W_+-W_-).
\]
The radial value of $x(W_+-W_-)$ minus the angular value is $2\Sigma t_1$, by the formula for $t_0$ applied to $kV$.
The divergence takes the opposite difference divided by $2\Sigma$, hence the plus sign before $2t_1$.
On the right the divergence is $\Box Z+4c\sigma Z$. Using \eqref{eq:scalarid} and $c^2 K_0=2\mu^2-4c\sigma$ gives the result, and then the last equality follows from $W$.

Let $D_i=\nabla^j h_{ij}$ in the next calculation only, $T_i=\xi^j h_{ij}$ and $v_i=\tfrac12 k^{ja}\nabla_j h_{ia}$. Direct differentiation using $\tr h=0$ gives
\[
 \divg (Jh)=\tfrac12 kD+2T+v,\qquad
 \divg(PP h)=P(D+2cv+4cT).
\]
In the second formula differentiating the two $P$ factors gives $cPT$ and $3cPT$. Thus $\Box V=(1+ck/2)D+c(2T+v)$ by \eqref{eq:twist} and Ricci flatness. On the other hand $\Box(PV)=P\Box V+2c\,\dd t_0$, since $\Box k_{ij}=2\nabla_i\xi_j$ and $\divg V=0$. Consequently the divergence of the right hand side of \eqref{eq:double} is
$2P\Box V+4c\,\dd t_0-\dd\Box Z+\dd(\divg W+F)=2P\Box V$.
Comparing sides cancels $v,T$ and gives $(P^2+\epsilon)D=0$. This proves transversality.

\paragraph{A first derivative identity.}
For any symmetric tensor define
\[
 U_i[h]=-\tfrac12 k^{ja}\nabla_j h_{ia}-\xi^j h_{ij}.
\]
For our transverse traceless tensor set
\[
 S_*=-\tr(k^2 h),\qquad
 C_x=-\frac{1}{2\Delta_x}D_-(\Delta_x^2 h_{xx}).
\]
Here the trace contracts the endomorphisms after using the metric to raise an index. We claim
\begin{equation}\label{eq:firstD}
 C_x-\tfrac12 D_+S_*-2xU_x[h]+4U_x[Jh]=0 .
\end{equation}
Here are the frame details. Put $F_j=g_j(\nabla_{e_{-j}}h)(e_x,e_j)$, summed only when indicated. Then $\sum_j F_j=0$. Differentiating $Jh$ in $U$ yields
\[
 -2xU_x[h]+4U_x[Jh]=-\sum_j j^2 F_j+
                       \sum_j(x+3j)g_j h_{xj}.
\]
Indeed the terms with derivatives of $h$ give the first sum, the differentiated $k$ terms give $-xT_x+\sum_j j g_j h_{xj}$, and the algebraic contractions add $2\sum_j j g_j h_{xj}$. The first sum with its minus sign is $-\Sigma_x(F_x+F_{-x})$. To evaluate these two terms use
\[
 \nabla_{e_x} e_x=0,\qquad
 \nabla_{e_{-x}}e_x=(g_x'/g_x) e_x
             -\sum_{j\ne\pm x}\frac{g_j}{g_x(x-j)}e_j .
\]
The off-diagonal coefficients follow by differentiating the eigenvector identity for $k$ and dividing by $x-j$. The $-x$ component is zero by nullity. For the first formula, differentiating the eigenvector identity along $e_x$ shows that $\nabla_{e_x}e_x$ is proportional to $e_x$. Its contraction with the Killing field $\xi$ is zero by $\xi_x=-1$, so the proportionality factor vanishes. Metric compatibility then gives the indicated diagonal coefficient. Since $S_*=-2\Sigma_x g_x h_{x,-x}$ by tracelessness, we obtain
\begin{align*}
 \Sigma_x F_x&= C_x+4xg_x h_{xx}
                 +2\sum_{j\ne\pm x}(x+j)g_j h_{xj},\\
 \Sigma_x F_{-x}&=-\tfrac12 D_+ S_*-2xg_x h_{x,-x}
                 -\sum_{j\ne\pm x}(x-j)g_j h_{xj}.
\end{align*}
In the second line the coefficient of $e_j$ in $\nabla_{e_x}e_{-x}$ is $g_j/[g_x(x+j)]$ for $j\ne\pm x$.
This follows from the connection formula with $x$ replaced by $-x$.
Thus the coefficient of $g_j h_{xj}$ in the sum is $2(x+j)-(x-j)=x+3j$ off the pair.
For $j=x,-x$ the coefficients are $4x,-2x$, respectively, also $x+3j$.
This proves \eqref{eq:firstD}.

For a symmetrized derivative we have
\[
 U[LV]=-\tfrac32\cL_\xi V-\tfrac12\dd(t_0+l).
\]
To verify this, commute the derivatives in $k^{ja}\nabla_j(\nabla_iV_a+\nabla_a V_i)$. The result is
$\nabla_i l-\xi^a\nabla_iV_a+\xi^a\nabla_a V_i+4(\nabla_i\xi^a)V_a$.
Indeed the two curvature terms are equal. The cyclic identity and skew symmetry give
\[
 k^{ja}R_{jiad}=\tfrac12 k^{ja}R_{jaid},\qquad
 k^{ja}\nabla_j\nabla_a V_i=\tfrac12 k^{ja}R_{jaid}V^d .
\]
Their sum is $4(\nabla_i\xi_d)V^d$ by the contraction above with $w=\xi^\flat$.
Adding the algebraic term of $U$ gives the assertion.

Trace \eqref{eq:double} to get $c^2 S_*=2\mu^2 Z+2F$. Hence
$S_*/2+2(t_0+l)/c=3\mu^2 Z/c^2$.
Since $cJh=LV-h$ and $\cL_\xi V=\sigma V$, \eqref{eq:firstD} becomes
\begin{equation}\label{eq:UX}
 (2x+4/c)U_x[h]=C_x-3\mu^2D_+Z/c^2-6\sigma V_x/c .
\end{equation}
We evaluate the remaining derivative with the one-variable equations. From $h_{xx}=2D_+ V_x/p_+$,
\[
 p_+ C_x=-D_+D_-W_++(2\rho'-2)V_x
                           -c\Delta_x D_+V_x/p_+ .
\]
This uses $D_-(\Delta_xD_+)-D_+(\Delta_xD_-)=-2\rho'$ and $\Delta_x''=2$. Differentiating \eqref{eq:sep1} gives
\[
 d_+ D_+D_-W_+=(H'-2cp_+K_0)Z+H D_+ Z-2c^2 W_- .
\]
Also $d_+D_+V_x=p_+(D_+^2 Z-2c V_x)$ and
$\Delta_xD_+^2 Z=(2\rho-\Delta_x')D_+Z+(A+\rho')Z+2c(W_++W_-)$.
Substitution gives
\begin{align*}
 p_+d_+ C_x
 &=(-H'+2cp_+K_0-c(A+\rho'))Z\\
 &\quad+p_+(A+\rho')D_+ Z+(2\rho'-2)d_+V_x .
\end{align*}
Replace $p_+D_+Z$ by $d_+V_x+cZ$. The coefficients of $Z,V_x$ are now $-H'+2cp_+K_0$ and $(A+3\rho'-2)d_+$.
The first has coefficients $3\mu^2(1+\epsilon)/c,6\mu^2,3c\mu^2$ in ascending powers of $x$, hence equals $3\mu^2d_+/c$.
For the second use
\[
 c^2(A+3\rho'-2)=3\mu^2 d_++p_+[6c\sigma-2\mu^2(2+cx)].
\]
Substitution gives
\[
 c^2 C_x=3\mu^2 D_+Z+(6c\sigma-2\mu^2(2+cx))V_x .
\]
Thus \eqref{eq:UX} gives $cU[h]=-\mu^2 V$ whenever $2+cx\ne0$, as will hold on the branch below.

\paragraph{The tensor wave equation.}
Let $\mathcal E=-2D\Ric-\mu^2$ on the Ricci-flat background. For transverse traceless $h$,
\[
 \mathcal E(Jh)=J\mathcal E(h)+L U[h].
\]
Indeed $Jh$ is traceless, $\divg(Jh)=T-U[h]$, and $\Box(Jh)=J\Box h+LT$ by the derivative identities for $k$ and transversality. Use the curvature commutation above and the term $-L\divg$ in $-2D\Ric$ on traceless fields. By covariance $\mathcal E(LV)=-\mu^2 LV$. It follows that
$(1+cJ)\mathcal E(h)=-L(\mu^2V+cU[h])=0$, proving \eqref{eq:FP}. This finishes the verification of separation.

\subsection{A growing branch at every mass}

\begin{proof}[Proof of the mode assertion in Theorem~\ref{thm:string}]
Return to $\lambda=\omega^2-\mu^2$ near zero with the same branch as before. Keep $m\oh>\mu$ fixed. First multiply \eqref{eq:curve} by $c^2$. At $c=0$ the resulting expression is $-8\mu^2\epsilon(1+\epsilon)$. There is a holomorphic solution $\epsilon=O(c)$ near zero, real for imaginary $c$ and real $\omega$, by the implicit function theorem.

For the angular equation put $x=-iy$. Define functions of $x$ by
\[
 G=p_+/d_+-p_-/d_-,\qquad B=p_+/d_++p_-/d_-,\qquad C=1/d_++1/d_- .
\]
Then $\Delta_x(V_x+V_{-x})=\Delta_x G Z'+(\rho B-c\Delta_x C)Z$. At $c=0$ the angular equation written with eigenvalue $\lambda_*$ is the operator \eqref{eq:ang} plus $a^2\omega^2-2am\omega$. Indeed its potential before splitting is
$(\omega y^2+q)^2/(a^2-y^2)+\mu^2 y^2$.
We give the reduction also for the vector equation below. Use $s=2$ here and $s=1$ with the vector sums there, setting $C=0$ for the vector.
Since $\pd_x=i\pd_y$, the extra terms are $D_y b_s\pd_y+v_s$, where
\[
 D_y=a^2-y^2,\qquad b_s=-iscG,\qquad
 v_s=-sc\rho B+s(s-1)c^2 D_y C .
\]
Both coefficients are smooth and $O(c)$ with each fixed number of derivatives.
For imaginary $c$ and real $\omega$, $p_\pm$ and $d_\pm$ at $x=-iy$ are real and $\rho$ is imaginary, so both coefficients are real.
Put $S=e^u S_0$ with $u'=b_s/2$ and $u(0)=0$.
Conjugating $-\pd_y D_y\pd_y+D_y b_s\pd_y+v_s$ leaves the divergence term and adds only
\[
 v_s-(D_y b_s)'/2+D_y b_s^2/4 .
\]
The smooth nonzero multiplier on the sphere preserves regularity at both poles.

Let $C_{\rm ang}>1$ bound the entire multiplication perturbation of the round Laplacian on the fixed azimuthal subspace, uniformly on both parameter disks.
For $2\ell>4C_{\rm ang}$ the free resolvent has norm $1/(2C_{\rm ang})$ on the circle of radius $2C_{\rm ang}$ about $\ell(\ell+1)$.
The Neumann series converges there as we scale the perturbation from zero to one.
The contour projection therefore keeps rank one, giving an angular eigenvalue
\[
 \Lambda_\ell(c,\lambda)=\ell(\ell+1)+O(1)
\]
with a smooth eigenfunction including the azimuthal factor. The error is bounded and holomorphic on fixed small disks and real on the physical real-frequency line.

Require $\lambda_*=\Lambda_\ell(c,\lambda)$ and put $c=i\mu t/L$. After multiplication by $c^2$ the difference $\lambda_*-\Lambda_\ell$ becomes $\mu^2(t^2-1)+O(1/L)$ uniformly near $t=1$. Rouch\'e's theorem gives a unique simple root there, $t=1+O(1/L)$, holomorphic in $\lambda$, real for real $\lambda$. Thus on a fixed disk we have
\[
 -ic=\mu/L+O(L^{-2}),\qquad
 \lambda_*=L^2+O(1),\qquad \epsilon=O(L^{-1}).
\]
The errors have these same orders under one $\lambda$ derivative on a smaller disk. For real $r\ge r_0$, $|1\pm cr|\gtrsim 1+r/L$, and $|d_\pm|\gtrsim(1+r/L)^2$ for radial indices. To check the reconstruction without a singular frame, let $p_j$ denote the four eigenvalues of $P$, with multiplicity. On the regular frame locus,
\[
 \det(P^2+\epsilon)=\prod_j(p_j^2+\epsilon),\qquad
 \det(1+cJ)=\prod_{i\le j}\frac{p_i+p_j}{2} .
\]
The second identity uses symmetric products of eigenvectors. Both identities extend by continuity of the determinants in smooth coordinates, including at the horizon, axis and coincident eigenvalues. The angular $p_j$ are $1+O(L^{-1})$. Opposite radial signs average to one. Equal signs give the radial factor itself. Mixed averages are $1\pm cr/2+O(L^{-1})$, bounded away from zero by the same radial estimate with $r/2$ (or by smallness of $cr$ on bounded intervals). Thus neither determinant vanishes, even where the eigenframe fails.

For the radial equation write $f=R$, $K$ as in \eqref{eq:rad}, and $P_1=-2cG$. Then
\[
 f''+(\Delta'/\Delta+P_1)f'
 +\left[\frac{K^2}{\Delta^2}-
 \frac{\mu^2 r^2+\lambda_*+2c\rho B}{\Delta}+2c^2 C\right]f=0 .
\]
All coefficients are real for real $\lambda$. Remove $P_1$ first by replacing $f$ by $\widetilde f=\exp(\tfrac12\int_{r_+}^r P_1)\,f$. On any fixed interval up to the matching radius the extra potential after multiplication by $\Delta$ is bounded and analytic in $r$ at $r_+$. The $K^2/\Delta$ term and the leading $L^2$ term are unchanged. Thus the Frobenius normalization, the bounded remainder in the $x=\operatorname{arcosh}((r-M)/b)$ equation of Section 2, and the real conserved current for $\widetilde f$ give Lemma~\ref{lem:inner} verbatim for $y=\sqrt\Delta\,\widetilde f$. The additional multiplier is one at the horizon.

On the outer interval the potential for $y$ in \eqref{eq:outer} is
\[
 U=\lambda+\frac{\mu^2 r^2+\lambda_*+2c\rho B}{\Delta}
 -\frac{K^2+b^2}{\Delta^2}-2c^2 C+
 \frac{P_1'}2+\frac{\Delta'}{2\Delta}P_1+\frac{P_1^2}4 .
\]
We give details of the change in the well. On $r\ge R$ the denominator bounds give
\[
 \begin{gathered}
 |G|\le C_1/(1+r/L),\quad |B|+|C|\le C_1/(1+r/L)^2,\\
 |P_1|\le C_1/r,\quad |P_1'|\le C_1/r^2 .
 \end{gathered}
\]
For $B$ use $p_+d_-+p_-d_+=2(1-c^2r^2+\epsilon)$. Hence $|2c\rho B|\le C_1 L$ and by Cauchy's estimate
\[
 |\pd_\lambda U|\le C_2(1/r+L/r^2),\qquad
 U(r,0)=L^2/r^2-2\alpha/r+O(L^2/r^3+L/r^2).
\]
The cancellation of the constant at infinity is the same as before. For $r=L^2 x/\alpha$ on fixed positive compact $x$ intervals, $B=-2/(c^2 r^2)+O((|c|r)^{-4})$. Thus at $\lambda=0$,
$2c\rho B=-4\sigma/c+O(L^{-1})=4L+O(1)$.
The scaled potential in Lemma~\ref{lem:well} is now
\[
 W(x)+4h_0/x^2+O(h_0^2).
\]
For the vector the corresponding shift is $2h_0/x^2$, as we check below.
Here is why neither shift changes the gap or the sign.
Use the partition in Lemma~\ref{lem:well} with the inner cutoff equal to one for $|x-1|\le\delta=h_0^{2/5}$ and zero beyond $2\delta$.
The localization error on unit vectors is $O(h_0^2/\delta^2)=o(h_0)$.
On the inner support the shifted potential $W_L+1$ differs from $(x-1)^2+2sh_0$ by
$O(\delta^3+h_0\delta+h_0^2)=o(h_0)$.
On the outer support it dominates a positive multiple of $\delta^2$.
Indeed the compact expansion gives this near one, and the global lower bound of Lemma~\ref{lem:well} persists after absorbing $O(L/r^2)$.
Since $\delta/\sqrt{h_0}\to\infty$ as a power, cutting off the first two oscillator states costs less than any power by Gaussian decay.
The same orthogonality conditions on the inner piece give the lower bounds since $\delta^2\gg h_0$.
Thus the coefficients become $2j+1+2s$ for $j=0,1$.

Write $b_H[y]=\|B_H^{1/2}y\|^2$ for the shifted form with the new potential.
The term $O(L/r^2)$ costs only $O(L^{-1})$ relative to the positive inverse square term, so \eqref{eq:coercive} still holds. In particular
\[
 \int_R^\infty (r^{-1}+Lr^{-2})|y|^2\,\dd r
 \le \|y/r\|\,\|y\|+L\|y/r\|^2\le C b_H[y].
\]
Thus on $|\lambda-E_0|\le\alpha^2/(2L^3)$ the relative form error remains $O(L^{-2})$, including the unchanged boundary estimate.
The gap still gives an $O(L)$ complementary inverse and hence an $O(L^{-3})$ Schur correction.
The same contour argument gives $\lambda=E_0+O(L^{-4})$ and $b_H[y]=O(L^{-2})$ for the normalized solution.
Subtracting the real potential at $\Rea\lambda$ now costs at most $C|\Ima\lambda|b_H[y]$ in the imaginary part, including the boundary difference.
This proves the relative estimate \eqref{eq:sign}, with the same strictly positive current.
In \eqref{eq:growth} the extra $O(L/r^2)$ is $O(1/L)$ relative to $L^2/r^2$, and $O(L^{-3})$ for $r\ge BL^2$.
The radial multiplier and its inverse grow at most polynomially by the bound on $P_1$.
This gives the growth law and the decay needed in $t_*$ time.

The ingoing power cancels in $Z$ as in Section 2. The tensorial expressions \eqref{eq:twist} are smooth in regular coordinates, so give a smooth ingoing tensor through the horizon, with exponential decay including derivatives. We verify nonvanishing and the invariant needed for the nonlinear application next.
\end{proof}

\subsection{The curvature test in five dimensions}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:string}]
Let $H$ denote the complex tensor just constructed, including its spacetime exponential, and $h=\Rea H$. We show that $h_{ij}h^{ij}$ is nonzero somewhere in every prescribed exterior annulus at a fixed time. Since this is a Lorentzian contraction the assertion requires proof.

For fixed large $\ell$ write $\nu_\infty=\sqrt{\mu^2-\omega^2}$ with positive real part. On the end $f'/f\to-\nu_\infty$, with derivatives of the quotient tending to zero. Write the radial equation as $y''=(\nu_\infty^2+U)y$. Solve for the logarithmic derivative $-\nu_\infty+v$ by the integral equation
\[
 v(r)=-\int_r^\infty e^{-2\nu_\infty(t-r)}
              (U(t,\lambda)-v(t)^2)\,\dd t .
\]
Here $U=O(1/r)$ for the fixed mode. On a sufficiently far end this is a contraction on a small sup-norm ball of functions tending to zero. Integration gives a decreasing-in-modulus solution, unique among square integrable solutions up to scale by the Wronskian (the derivatives also decay). Differentiating the Riccati equation gives the derivative limits. The multipliers relating $f$ to $y$ have logarithmic derivatives tending to zero with derivatives, as required.

We also need control after multiplication by powers of $r$. For each $N$ choose $P_N=\sum_{j=1}^N b_j r^{-j}$ so that
\[
 P_N'-2\nu_\infty P_N-U+P_N^2=O(r^{-N-1}).
\]
The rational potential has an expansion at infinity. At order $j$ the new coefficient has multiplier $-2\nu_\infty\ne0$.
Subtract the integral equations for $v$ and $P_N$. On $[r,\infty)$ the supremum of their difference is bounded by
\[
 C_N r^{-N-1}+\frac{\sup_{[r,\infty)}|v+P_N|}{2\Re\nu_\infty}\sup_{[r,\infty)}|v-P_N|.
\]
Absorb the last term for large $r$. The differential equation gives the same error order after any fixed number of derivatives by induction. Taking $N$ larger therefore permits termwise differentiation to any prescribed finite order.

At fixed angles away from the axis work in the real orthonormal frame obtained by normalizing the sums and differences of the two principal pairs, taking the real and imaginary parts for the angular pair. Its time and radial vectors tend to $\pd_t,\pd_r$ in asymptotically orthonormal components, up to fixed signs. In this frame
\[
 H=e^{-i\omega t+im\ph} f(r)r^{-2}\big(H_\infty(\theta)+o(1)\big)
\]
componentwise, where the error admits a radial derivative tending to zero and bounded angular derivatives locally. To see the orders, $V_{\pm r}$ divided by the scalar radial and phase factor is $O(1/r)$ and the angular components are $O(1)$. For a repeated radial index use $h_{xx}=2D_+V_x/p_+$ in the complex reconstruction. For opposite indices use $S_*=K_0 Z+4t_1$ from \eqref{eq:double} and $S_*=-2\Sigma_x g_x H_{x,-x}$. Here $t_1$ divided by the same scalar factor is bounded by its pair formula $2\Sigma t_1=r(W_+-W_-)_{r}-(-iy)(W_+-W_-)_{-iy}$. Thus the opposite radial component is $O(1/r^2)$ and the opposite angular component $O(1)$ before normalizing the frame. Repeated angular components are bounded before normalization. For indices from different pairs the connection is
$\nabla_{e_x}e_z=(e_z-e_x)/(x-z)$, by differentiating the eigenvector relation and using $[e_x,e_z]=0$. The numerator $(LV)_{xz}$ is bounded and the denominator $2+c(x+z)$ has size comparable to $r$ for fixed mode. Each angular vector acquires an additional factor of order $1/r$ on normalization. All the indicated scaled limits exist since the coefficients are rational in $r$ and the radial logarithmic derivative has the limits just proved. In particular
\[
 \lim_{r\to\infty}r^2 H_{r,r}/(e^{-i\omega t+im\ph}f)
       = 2(\sigma-\nu_\infty)^2 S(a\cos\theta)/c^2
\]
where the indices here refer to $e_{+r}$. This is nonzero at any angle with $S\ne0$.

The leading divergence constraint in the orthonormal frame gives
$|\sigma|\,|(H_\infty)_{0j}|=|\nu_\infty|\,|(H_\infty)_{1j}|$ for each $j$, where $1$ is radial. Indeed all angular derivatives and connection terms are lower order. Since $|\nu_\infty/\sigma|\to0$ as $\ell\to\infty$, the Hermitian contraction $(H_\infty)_{ij}\overline{H_\infty}^{ij}$ is strictly positive wherever $H_\infty\ne0$ for large $\ell$. The negative mixed terms have magnitude at most $2|\nu_\infty/\sigma|^2$ times the squared spatial norm and a zero spatial block would force the full tensor to vanish. Thus $H_{ij}\overline H^{ij}$ is nonzero somewhere. Its stationary spatial coefficient is real analytic in $r>r_+$ at fixed such angle by the radial equation. It cannot vanish throughout any prescribed open interval. Averaging $h_{ij}h^{ij}$ in azimuth gives half this Hermitian contraction, so the desired real test follows. Translation in regular time changes the average by the common exponential factor.

Use now $h_1=h\cos(\mu Y)$ with $Y$ the arclength coordinate on the circle, $\mu$ any positive Fourier frequency. This satisfies the linearized vacuum and gauge equations by \eqref{eq:FP}. The nonzero-harmonic inversion, exact correction and complete-data proof of Section~\ref{sec:vacuum} apply with $p=1$ without any further changes. The linearized curvature block on the complementary two-forms, here the mixed planes, is
$C_i{}^j=\tfrac12\mu^2\cos(\mu Y)h_i{}^j$ by varying $R_{iYjY}$. It has trace zero. Expansion by principal minors gives
\[
 [z^8]\det(1+z\mathcal R(g))=
 -\tfrac18\mu^4\cos^2(\mu Y)\det B\, h_{ij}h^{ij}
     +O(e^{5\gamma\tau/2}) .
\]
Indeed a minor of order eight needs at least two perturbed entries, and at quadratic order all six background indices occur, leaving the second elementary symmetric function of $C$. The error follows from the $O(e^{3\gamma\tau/2})$ remainder in the metric in smooth compact norms. The nonzero azimuthal average proved above therefore gives fixed invariant separation on translating a sufficiently early time to zero. This proves Theorem~\ref{thm:string}.
\end{proof}

\section{The real Einstein--Proca system}\label{sec:proca}

There is a four-dimensional vector counterpart. In the normalization $G_{ij}=T_{ij}$ use a real one-form $A$ and write
\begin{align}
 F&=\dd A,\qquad \nabla^i F_{ij}=\mu^2 A_j,\label{eq:proca}\\
 T_{ij}&=F_{ia}F_j{}^a-\tfrac14 g_{ij}F_{ab}F^{ab}
       +\mu^2(A_i A_j-\tfrac12 g_{ij}A_a A^a).
\end{align}
We use the usual separated potential for Proca \cite{Proca,DolanV}. Nonlinear numerical evolution in the complex vector model is studied in \cite{EP}.

\begin{theorem}[Massive spin one]\label{thm:proca}
For every $0<|a|<M$ and every $\mu>0$, Theorem~\ref{thm:main} holds for Einstein--Proca, replacing $\phi$ by $A$, the leading scalar by a growing Proca mode and the two tests in \eqref{eq:observable} by $|R_g|\ge c'>0$ for the spacetime scalar curvature. The data norm uses the tangential potential in $H^k$ and the electric field in $H^{k-1}$, with the same exponential weight. For every fixed $m\oh>\mu$ the modes can be chosen with the asymptotics of \eqref{eq:freq} with coefficient $3$ in place of $1$ in front of $\alpha^2 L^{-3}$.
\end{theorem}

\begin{proof}
\textbf{Linear modes.}
Use the coordinates and notation of Section~\ref{sec:string}, now with
\[
 P A=\dd Z,\qquad A_{\pm x}=D_\pm Z/p_\pm,\qquad
 \lambda_*=(c\sigma-\mu^2)/c^2-ciq .
\]
In \eqref{eq:scalarspin} replace $2c(V_x+V_{-x})$ by $c(A_x+A_{-x})$. Then
\[
 \begin{aligned}
 D_-(\Delta_x A_x)+D_+(\Delta_x A_{-x})
  &=\frac{-2(\mu^2x^2+\lambda_*)+2cx\rho'-2c\rho}{1-c^2x^2}Z\\
  &=-2(\lambda_*+ciq)Z .
 \end{aligned}
\]
Indeed differentiate the two quotients, using the scalar equation to eliminate the second derivative and $\Delta_x(D_++D_-)Z=2\rho Z$. Subtraction of the paired equations gives
$\divg A=0$, $\Box Z=\mu^2 Z+2c\,\xi^i A_i$. Now $\Box(PA)=P\Box A+2c\,\dd(\xi^i A_i)$ as in the double twist calculation. Since $\Box\dd Z=\dd\Box Z$ on Kerr, $P(\Box-\mu^2)A=0$, proving the linear Proca equation.

The angular and radial proof in Section~\ref{sec:string} applies with the following explicit changes. In the combination $\Delta_x(A_x+A_{-x})$ use
$G=1/p_+-1/p_-$, $B=1/p_++1/p_-$ and omit the term involving $C$. The multiplier of this combination is halved. The angular equation still has the same unperturbed operator and a smooth perturbation after conjugation. The equation $c^2(\lambda_*-\Lambda_\ell)=0$ with $c=i\mu t/L$ again has leading term $\mu^2(t^2-1)$ near $t=1$, so the identical simple-root argument applies. In the radial potential use $P_1=-cG$, omit $-2c^2 C$, and replace $2c\rho B$ by $c\rho B$. The bounds and real-frequency current are unchanged, while on the scaled well $c\rho B=2L+O(1)$ at $\lambda=0$. This gives the oscillator shift $2$, hence the coefficient $3$ and the claimed sign and logarithmic limit. The smooth reconstruction uses the invertible $P$.

The real part of the resulting mode has a nonzero squared Lorentzian norm somewhere in any prescribed annulus. Indeed on the end, after division by $e^{-i\omega t+im\ph} f(r)/r$, its complex coefficient has a limit in the orthonormal frame of the preceding section. The limiting component on $e_{+r}$ is $(\sigma-\nu_\infty) S/c$, and the angular components have limits by the factor $1/r$ in normalizing their vectors. The leading divergence equation gives $|\sigma|\,|A_{\infty,0}|=|\nu_\infty|\,|A_{\infty,1}|$. Thus the Hermitian contraction is positive at large $r$ at an angle with $S\ne0$. The same analyticity and azimuthal averaging argument applies. In particular the tangential data are nonzero, since a purely normal one-form has nonpositive squared norm.

\paragraph{Formal orders.}
At each higher order solve the reduced Einstein equation with the trace-reversed stress tensor as in Section 6. For the vector equation the source on the Kerr background has coefficients in $\cS$, since it contains a vector factor. In taking the formal source we may include second derivatives of the vector. For any prescribed one-form source $f$ of this class solve
\[
 \nabla^i(\dd A)_{ij}-\mu^2 A_j=f_j
\]
on Kerr as follows. At a transformed parameter away from poles invert the one-form $\Box-\mu^2$ on $f-\mu^{-2}\dd\divg f$, using Section~\ref{sec:vacuum}. Then $\divg A=-\mu^{-2}\divg f$ by commuting the divergence through the wave on a Ricci-flat background and using the massive scalar inverse. This gives the desired equation there. Take residues as in \eqref{eq:residue}, with transformed derivatives at the running parameter, avoiding both pole sets on the small circle. This supplies polynomial coefficients even at resonances. The stress is divergence free formally, by \eqref{eq:proca}, $\dd F=0$ and $\divg A=0$ (take a divergence in \eqref{eq:proca}). Thus the Einstein gauge vanishes formally as before.

For clarity, when $F=\dd A$ and $Q_j=\nabla^i F_{ij}-\mu^2 A_j$, the identity before imposing the field equation is
\[
 \nabla^i T_{ij}=Q_a F_j{}^a-A_j\nabla^a Q_a.
\]
Indeed $\dd F=0$ gives $F^{ia}\nabla_i F_{ja}=\pd_j(F^{ia}F_{ia})/4$, which cancels the Maxwell trace derivative.
The mass term contributes $\mu^2(A_j\divg A-A^a F_{ja})$. Antisymmetry gives $\nabla^a Q_a=-\mu^2\divg A$ since the contracted commutator pairs Ricci with $F$.
Both $A$ and $F$ start at amplitude order one. Thus the matter equation through order $m-1$ suffices for conservation through order $m$, even with polynomial factors in time.

\paragraph{An evolution without second metric derivatives in the matter system.}
Retain both $A$ and $F$ as unknowns. In addition to the reduced Einstein equation use
\[
 \divg A=0,\qquad \iota_n(\dd A-F)=0,\qquad
 \iota_n\dd F=0,\quad
 (\nabla^i F_{ij}-\mu^2 A_j)_{\rm tangential}=0.
\]
The formal solution with $F=\dd A$ satisfies all of these equations and gives a flat residual after cutoff summation. In a local orthonormal frame with $e_0=n$, the principal equations for the components of $A$ are
$\pd_0 A_0=\sum_i\pd_i A_i$ and $\pd_0 A_i=\pd_i A_0$ with $i$ spatial. For $E_i=F_{0i}$ they are
\[
 \pd_0 E_i=\sum_j\pd_j F_{ji},\qquad
 \pd_0 F_{ij}=\pd_i E_j-\pd_j E_i .
\]
These are symmetric hyperbolic with the sum of component squares counting $i<j$ once. Each spatial symbol on a unit covector has norm at most one, by rotating to the first coordinate. Frame and connection terms use at most first metric derivatives. Hence the sum of the Einstein wave energy at order $k$ and the squared weighted spatial $H^k$ norms of the first-order variables satisfies the estimate of Section~\ref{sec:energy} after taking the square root. Indeed the first-order flux has the same outgoing sign by the symbol bound. Its commutators use at most $k$ derivatives on first metric derivatives and at most $k$ on the matter variables. Einstein sources use no matter derivatives. Coefficient differences cost at most one derivative on the second solution in the first-order equations, so the difference estimate again holds one order lower.

For local existence apply the construction on page~\pageref{par:localconstruction}. Adjoin the first metric derivatives as in the wave reduction. Choose the spatial frame by orthonormalizing the coordinate vectors on each slice. Its derivatives now enter only as smooth functions of the enlarged state. The shift adds a scalar matrix to each matter symbol and the lapse scales its symmetric part. Thus the wave symmetrizer and the identity on the matter variables form a positive block symmetrizer. The same regularization and outflow argument applies to the combined system. The limiting construction therefore gives a smooth solution with the prescribed expansion.

\paragraph{Frame changes.}
On a chart overlap use common coordinates. The normal agrees and the spatial frames differ by an orthogonal matrix $O(x,g)$. On the normal and spatial components of $A$, the electric field and the spatial two-form the change is
$T=1\oplus O\oplus O\oplus\bigwedge^2 O$.
This is orthogonal when we count each pair once. If $\pd_\tau V=M^i\pd_iV+HV$, differentiation of $V'=TV$ gives
\[
 M'^i=TM^iT^{-1},\qquad
 H'=THT^{-1}+(\pd_\tau T-M'^i\pd_iT)T^{-1}.
\]
Only first metric derivatives enter. After removal of the regularization, local uniqueness on smaller cones therefore identifies the tensors. No commutation of smoothing with $T$ is needed.

Write $\|v\|_{j,w}=\|wv\|_{H^j}$ for the weight of Section~7. The product estimate on each chart bounds $\|T wV\|_{H^j}$ by $C\|T\|_{H^k}\|wV\|_{H^j}$ for $j=k-1,k$. The same holds for $T^{-1}$. Uniform local coefficient bounds and bounded overlap give equivalence after summing squares.

\paragraph{Differences in a moving frame.}
For two metrics use the same frame rule in one chart. Write $V_a=S(x,g_a)v_a$ for the full map from coordinate components, including lapse and shift. With $\delta$ denoting first minus second, we have
\[
 \delta V=S_1\delta v+(\delta S)v_2,\qquad
 \delta S=\int_0^1 S_g(x,g_2+t\delta g)[\delta g]\,\dd t .
\]
Smooth composition and the same product estimate bound the second term in $\|\cdot\|_{j,w}$ by $C\|\delta g\|_{j,w}\sup_{\rm charts}\|v_2\|_{H^k}$. The inverse map gives the converse estimate.
Subtract the frame equations before differentiating. The extra terms are $(\delta M^i)\pd_iV_2+(\delta H)V_2$. Both coefficients depend smoothly on the metric and its first derivatives, which we denote together by $U$. Put the weight on the difference. The $H^{k-1}$ algebra estimate bounds these terms in $\|\cdot\|_{k-1,w}$ by
$C\|\delta U\|_{k-1,w}\sup_{\rm charts}\|V_2\|_{H^k}$.
Thus the change of frame costs no further derivative.

Put $B=\dd A-F$. It is spatial and $\mathcal L_n B=\iota_n\dd B+\dd\iota_n B=0$. The one-form $Q$ is normal and divergence free by antisymmetry and $\divg A=0$. Thus if $Q^\sharp=q_0 n$, then $n(q_0)+q_0\divg n=0$.
Write $n=N^{-1}(\pd_\tau-\beta)$ with spatial shift $\beta$.
The two transport equations have bounded lower order coefficients and speed $-\beta$, directed out at the inner edge.
For the sum $E$ of the squared reference $L^2$ norms of $B,q_0$, integration by parts gives $E'\le K E$ with uniform $K$.
The formal defects vanish to all orders. The smooth past estimates therefore give $E(s)=O(e^{As})$ for every $A>0$ as $s\to-\infty$.
Taking $A>K$ in $E(\tau)\le e^{K(\tau-s)}E(s)$ gives $B=Q=0$.

The stress is now exactly conserved. The homogeneous gauge argument of Proposition~\ref{prop:flat} completes the Einstein equations. Taking the trace gives $R_g=\mu^2 A_i A^i$. The linear test above and the past error estimate prove the invariant departure and the initial norm lower bound by azimuthal integration. The leading exponential gives the waiting time as in the scalar case.

\paragraph{Initial data.}
For completion interpolate the tangential $A$ and the electric vector density $\sqrt{\det h}\,E^i$, using local density notation with $h$ the spatial metric. Prescribe the spatial $F$ as the exterior derivative of the tangential potential. The normal Proca equation is $-\divg_h E=\mu^2 A(n)$ for $E_i=F_{ni}$, as follows by contracting with $n$ and using antisymmetry. It determines $A(n)$ algebraically in the metric and the prescribed density and its divergence. Consequently the matter contributions to the Hamiltonian and momentum constraints, $-2T(n,n)$ and $2T(n,\cdot)$ on tangent arguments, are smooth zeroth order in $(h,k)$ with fixed interpolated functions, and vanish to second order in the matter data. The projected correction and balance in Section~\ref{sec:glue} apply unchanged. The matter constraints persist during the correction by construction. These data determine the evolution locally in wave gauge by the just described system, and the usual geometric uniqueness argument applies. This proves the theorem.
\end{proof}

\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research system operated by Nth Research Collective.
Beyond assisted with the literature search, the development and checking of the proofs, and the text.
The author accepts full responsibility for all mathematical claims and proofs. This preprint has not been peer reviewed.

\end{document}